\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.14in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{deep}{RGB}{23,58,80}
\definecolor{ink}{RGB}{9,87,91}
\usepackage{fancyhdr}
\usepackage[colorlinks,linkcolor=deep,citecolor=ink,urlcolor=ink,bookmarksnumbered,unicode]{hyperref}
\hypersetup{pdftitle={Power-of-two witnesses for graph and tensor isomorphism},pdfauthor={},pdfsubject={Restricted acceptance and finite group actions}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lem}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{ex}[theorem]{Example}
\newtheorem{rem}[theorem]{Remark}
\newcommand{\EP}{\mathsf{EP}}
\newcommand{\ListP}{\mathsf{ListP}}
\newcommand{\SPP}{\mathsf{SPP}}
\newcommand{\GapP}{\mathsf{GapP}}

\newcommand{\NP}{\mathsf{NP}}

\newcommand{\FewP}{\mathsf{FewP}}
\newcommand{\cP}{\mathsf{\#P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\F}{\mathbb F}

\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\small\scshape\color{ink} Computational complexity \enspace / \enspace Finite groups\par}
\vspace{1em}
{\LARGE\bfseries\color{deep} Power-of-two witnesses for graph\\[4pt] and tensor isomorphism\par}
\vspace{1em}
\endgroup
\begin{abstract}
We construct polynomial-time verifiers whose number of accepting strings is zero on negative inputs and a power of two on positive inputs. The problems include graph automorphism, graph isomorphism and isomorphism of dense tensor systems over explicit finite fields, with or without simultaneous determinant constraints. A unique witness of maximum score in a polynomial range suffices for the graph results. A separate interpolation argument gives closure of $\EP$ under positive truth-table reductions. For tensors we compute signed statistics of the source stabilizer order by certifying a nilpotent normal subgroup, quasisimple components and a permutation action on polynomially many labels. A family of ordinary counts indexed by primes permits conversion to unsigned acceptance. The construction allows any common integer base at least two. It uses the classification of finite simple groups in the tensor case.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section[2]{\addvspace{.38em}\@dottedtocline{1}{0em}{2em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Questions about the number of witnesses}\label{sec:intro}

A graph with a nonidentity automorphism can have almost any sort of ambiguity in its natural witness set. Even the complete graph on $d$ vertices gives $d!-1$ witnesses. Can one arrange that the positive number of witnesses belongs to a short list known from the input? Can one use just the powers of two? The freedom to choose the verifier is essential.

Borchert, Hemaspaandra and Rothe introduced $\EP$ and asked both about graph automorphism in $\ListP$ and about closure of $\EP$ under union and disjunctive reductions \cite[Section 4]{BHR}. We give affirmative answers to these questions. We also study matrix actions for which the degree of a faithful permutation representation is potentially exponential in the input length. For these actions even the construction of an appropriate witness for a subgroup can require substantial work.

\subsection{Main statements}
A \emph{count} is the number of binary strings of a prescribed polynomially bounded length passing a deterministic polynomial-time test. The length is computable in polynomial time. Padding by prescribed zeroes gives the usual fixed-length convention. These are the functions of $\cP$ \cite{Valiant}. A language lies in $\EP$ if some count is zero outside the language and belongs to $\{2^j:j\ge0\}$ inside it. The definition of $\ListP$ allows instead a list of positive integers printed in polynomial time from the input. The witness length gives the inclusion $\EP\subseteq\ListP$. A base $b$ variant uses $b^j$ in place of $2^j$. When we supply $b$ in binary we charge its bit length.

\begin{theorem}[Permutation actions]\label{thm:graphs}
Graph Automorphism and Graph Isomorphism belong to $\EP$. More generally, let $X$ be a subset of a symmetric group of polynomial degree, specified by a uniform polynomial-time element test. Suppose that $X$ is empty or a translate of a subgroup. Nonemptiness has a verifier with a power of $b$ witnesses on positive inputs and none on negatives, for every supplied $b\ge2$.
\end{theorem}

\begin{theorem}[Positive combinations]\label{thm:closure}
The class $\EP$ is closed under polynomial-time positive truth-table reductions, including union, disjunction and monotone thresholds. For a polynomial list of counts whose positive values are powers of the same supplied base $b$, the corresponding monotone decision has a count with positive values of the same form. The assertion continues to hold relative to a common oracle.
\end{theorem}

The reduction here is nonadaptive. Its decision function is monotone on the entire Boolean cube, including answer patterns that need never arise. The analogue for arbitrary lists holds for a constant number of queries. We also prove closure of $\ListP$ under polynomial disjunctions.

\begin{theorem}[Finite-field tensors]\label{thm:tensors}
Over an explicitly presented finite field, ordinary and special-linear isomorphism of dense tensor systems belong to $\EP$. The assertion includes repeated spaces, dual spaces, arbitrary explicitly listed slot patterns and simultaneous product constraints on determinants. The field may vary with the input.

More precisely, let $H$ be the homogeneous stabilizer of the source and let $\Omega$ count prime factors with multiplicity, with $\Omega(1)=0$. For a supplied integer $b\ge2$ there are polynomially bounded, polynomial-time computable integers $T,m$ such that the number of accepting words is
\[
 \begin{cases}
 0 &\text{if no comparison exists},\\
 b^{T+(m+1)\Omega(|H|)} &\text{if a comparison exists}.
 \end{cases}
\]
No group data for $H$ are supplied to the verifier.
\end{theorem}

The precise encoding is given in Section~\ref{sec:input}. The dimensions count towards the input length even when some tensors are empty. Each change of basis acts consistently on all occurrences of its space.

\begin{theorem}[Order statistics]\label{thm:order}
For the tensor model, every polynomial-bit integer statistic of $|H|$ computable in polynomial time from the input and the complete ordered prime factorization of $|H|$ is a $\GapP$ function of the input alone. One may also multiply the statistic by the decision bit for isomorphism. In the latter case the signed representation can be required to have neither positive nor negative witnesses on negative instances.
\end{theorem}

A signed representation gives each accepted word sign $+1$ or $-1$. Its value is the signed sum. Equivalently it is a difference of counts. We use the notation $\GapP$ for these functions, and $\SPP$ for languages whose indicator functions lie in $\GapP$ \cite{FFK}. In particular the individual bits of the order and of its padded factorization have $\SPP$ tests. These are assertions about sums. A numerical output need not be obtainable deterministically in polynomial time.

\subsection{Three different ways to use symmetry}

For graphs we can rank the witnesses so that the best rank has just one witness. No verification of maximality occurs. A recurrence on binary strings transfers a unique maximum to a power-of-two count. The recurrence pays for the value of the score rather than just the number of bits used to write it. We therefore use subgroup order \emph{bit length} in the permutation argument.

For tensors we obtain a weaker property at the best score. Many records can contribute there with opposite signs, but their signed mass is one. The same records report a common order. The mass-one property gives the statistics of Theorem~\ref{thm:order}. To obtain an ordinary count, we also use a different family of records, with no negative signs, indexed by prime divisors of the ambient order. A Sylow conjugacy formula predicts their top multiplicities. This results in an ordinary count whose positive value is a power of the desired base times a known integer, possibly with large odd factors. Section~\ref{sec:conversion} removes that integer.

For positive truth tables we use a third idea. A polynomial which vanishes at each allowed nonzero value can select an unknown support set. Its coefficients have signs. After regrouping terms by all the indices that contribute a witness, monotonicity gives a sufficiently large positive term in each group. One complement inside a fixed domain then removes its negative terms. This proof does not need groups.

\subsection{Context}

The use of a short list of permitted counts belongs to the study of restricted acceptance \cite{BHR,HJNP}. Unambiguous computation allows at most one accepting path \cite{ValiantUP}. Bounded ambiguity allows polynomially many. The inclusion $\FewP\subseteq\EP$ in \cite{BHR} already shows that the permitted positive counts need not contain a long initial interval. Iterative constant-setting exploits the values of binomial polynomials at small integers \cite{HJNP}. Our highest-score construction can tolerate exponentially many witnesses below the best score. The elementary proof for graph automorphism uses the stabilizer observation of K\"obler, Sch\"oning and Tor\'an \cite{KST}.

For permutation actions, the availability of short generating sets and efficient algorithms for stabilizers goes back to work including \cite{FHL,Luks,Seress}. Arvind and Kurur proved Graph Isomorphism in $\SPP$ using permutation-group methods \cite{AK}. Arvind and Vinodchandran treated group-definable languages \cite{AV}. Counting orbit representatives, counting stabilizers and deciding nonemptiness of transporters naturally involve different normalizations. See also \cite{Hulpke,PakZhang}. Here the record for a permutation coset uses its least element only relative to a \emph{proposed} subgroup.

Tensor isomorphism provides a test of what survives when the acting groups have large permutation degree. For reductions among tensor, algebra and group problems we refer to \cite{GQ,CGQTZ}. The exact signed test in \cite{Ganz} gives a $\GapP$ indicator over varying finite fields. We use the prime-subgroup encodings and section methods of that work, giving the versions required here in Sections~\ref{sec:arithmetic}--\ref{sec:records}. In particular these methods provide ordinary witnesses for local counts. An arbitrary signed indicator alone would give no guarantee about the absence of either sign on negative instances. We prove this support property as part of our construction. No inclusion between arbitrary $\SPP$ and $\EP$ languages is assumed.

\subsection{Organization of the tensor proof}

For readers interested in the complexity consequences, the two hypotheses in Section~\ref{sec:conversion} isolate the group theory. Sections~\ref{sec:arithmetic}--\ref{sec:records} prove the unsigned prime count. The signed source count requires more structure. The argument splits into four tasks.
\begin{enumerate}
\item Pass to graded matrices. The unipotent kernel is handled by linear displacement tests. Refinement by radical layers makes the eventual component actions semisimple.
\item Describe the Fitting subgroup by its primary factors. Use characters of characteristic subgroups of class at most two to produce short permutation actions.
\item Describe components by small conjugacy classes or by maps from explicitly presented groups of Lie type. In the latter case remove the multiplicity of the maps by signed weights.
\item Certify a subgroup of the permutation image on labels. Combine its index with orders in the kernel to obtain a divisor of the true order. Equality and a bounded number of further priorities force the intrinsic data.
\end{enumerate}
The classification is used for the third task. The first two main theorems, the conversion argument and the unsigned count with a known scale are independent of it.

\section{Scores and permutation actions}\label{sec:graphs}

\begin{definition}
Write $\mathcal M$ for the languages admitting an ordinary verifier with an integer score attached to every accepted word. Scores lie between $0$ and a known polynomial bound $s$ and are computable in polynomial time from the input and word. On every positive input exactly one word achieves the largest score attained. On negative inputs there are no accepted words.
\end{definition}

A verifier need only recognize a word and compute its score. In particular, certifying that a given word is the best may be difficult. A bound on the bit length of the score alone would make the definition vacuous as a restriction on $\NP$, since a lexicographic ordering of all binary witnesses then suffices.

\begin{lem}\label{lem:score}
For a verifier in the definition with words of length $m$, there is an ordinary count equal on positive instances to $b^{h(m+1)}$, where $h$ is the maximum occupied score. It is zero on negatives.
\end{lem}
\begin{proof}
Let $c_i$ count words with score $i$. Start with the empty string, always rejected. Append a digit in base $b$ and $m$ further digits at each step, for $i=0,\ldots,s$. Each digit has one fixed binary encoding. Test the legality of \emph{all} digits before evaluating acceptance. Write $t_i=(i+1)(m+1)$, and use $F_i$ for the count after step $i$, starting at $F_{-1}=0$.

If the first appended digit is zero, require all $m$ new digits to vanish and retain the previous answer. If it is one, require a binary word of score $i$ in the new positions and a negative answer on the preceding string. Other digits in the first position reject. Consequently
\[
 F_i=F_{i-1}+c_i(b^{t_{i-1}}-F_{i-1}).
\]
The second summand uses one evaluation of an earlier deterministic predicate on a specified string. The whole test uses a single pass over the rows. Where $c_h=1$ the two terms add to $b^{t_{h-1}}$. All subsequent empty rows preserve that count. If all rows are empty the count stays zero.
\end{proof}

\begin{ex}
For $m=3$ and base two suppose that the successive row counts are $5,2,1,0$. The new counts are $5$, $5+2(16-5)=27$, $256$, $256$. The exponent reveals the highest score. The two lower counts have no effect on that exponent. Even if the final row is the only nonempty one, the strings used in its test include full earlier domains.
\end{ex}

A language with at most polynomially many witnesses on each input belongs to $\mathcal M$. Use a nonempty strictly increasing list of distinct witnesses, scored by its length. The only list of maximum length is the list of all witnesses. This gives another proof of $\FewP\subseteq\EP$. For a polynomial family of instances of an $\mathcal M$ language, a conjunction uses the sum of the scores of a tuple. A disjunction first favors the earliest successful instance and then its highest score. A single polynomial bound on the scores permits the two priorities to be combined into one by mixed radix.

\subsection{Graph automorphism}
We apply the stabilizer observation of \cite[Theorem 3.4]{KST} in the following form.

Use a nonidentity automorphism $\pi$ of a graph on $[n]$ as a witness. Write $i$ for its first moved point and $j=\pi(i)$. Maximize $i$ and then minimize $j$, using score $(n+1)i+n-j$. At the largest possible $i$ the subgroup fixing $1,\ldots,i$ pointwise is trivial, since any nonidentity element there would move its first point later. Two automorphisms realizing the same optimal pair agree on the first $i$ points, so their quotient in the appropriate order lies in that trivial subgroup. They are equal. This proves $\mathrm{GA}\in\mathcal M$.

Here we include only the entries of the permutation in the witness. In particular, we never include a choice of decomposition as a product of generators. The score is at most $(n+1)n+n$. The case of a graph on zero or one vertices has empty support. Lemma~\ref{lem:score} now gives the claim about Graph Automorphism, answering the question in \cite[Section 4]{BHR} about $\ListP$.

\subsection{Implicit permutation cosets}\label{sec:perms}

Let $d$ be polynomially bounded in the instance length. Suppose each input $x$ specifies by uniform polynomial-time membership a subgroup $H_x\le S_d$ and a set $X_x$ either empty or a left coset $gH_x$. These properties hold for all inputs, with a fixed convention on malformed ones. For promises the same argument gives only the corresponding promise conclusion. We need no generators of $H_x$ in the input.

For the permutation group algorithms we use Arvind and Kurur \cite{AK}. From a generating set one can compute point stabilizers, orbits, representatives and the least element of a prescribed coset in polynomial time. The order is obtained as a product of orbit sizes along the point stabilizer chain.

Use the following canonical encoding of any $K\le S_d$. At level $i$ take the subgroup fixing all smaller points, and for each possible image of $i$ list the least permutation realizing it in that subgroup, in increasing order of images. These are coset minima for the next stabilizer. The list, with standard delimiters and no extra data, is a generating set by successive coset decomposition. It has at most $d^2$ entries. To check a proposed encoding, generate the subgroup of its entries, recompute the entire encoding and require equality.

A witness consists of this canonical code for $K\le H_x$, checked by membership of all generators, and a permutation $u\in X_x$ required to be the least element of $uK$. Score the witness by
\[
 \left\lfloor\log_2 |K|\right\rfloor .
\]
The bit length of the order suffices. Every proper subgroup of $H_x$ has order at most $|H_x|/2$, hence strictly smaller score. When $X_x$ is nonempty the top witness must use $K=H_x$. There is exactly one code, and $u$ has to be the least element of $X_x$. When $X_x$ is empty no witness passes. Thus the language belongs to $\mathcal M$.

For graph isomorphism the homogeneous subgroup is the automorphism group of the source. A difference in vertex counts is rejected directly. When both sets of vertices are empty the unique empty permutation is an isomorphism. This proves the graph assertions of Theorem~\ref{thm:graphs}.

\textbf{Membership in $X_x$ alone suffices.} First require $u\in X_x$. Then $H_x=u^{-1}X_x$, so for each generator $g$ one tests $ug\in X_x$. This works even when the subgroup is completely implicit. The empty case has no passing $u$. This proves the remaining assertion of Theorem~\ref{thm:graphs}. It is essential that every nonempty set under consideration be a coset.

This includes intersection nonemptiness for polynomially many given permutation cosets. Each intersection containing $u$ is $u$ times the intersection of the underlying subgroups. It includes graph comparison by even permutations as well. More generally the same reasoning works whenever each subgroup has a unique polynomially checkable code with verifiable generators, polynomial-time order computation and a polynomially checkable unique representative for a specified coset. The size parameter must bound the code length and logarithm of ambient order polynomially. The permutation proof alone gives no such general algorithms for succinct matrix groups.

\begin{rem}[Why canonical lists are needed]
Consider the positive instance $X=S_3$. With a certificate for a subgroup by an ordered pair of generators, there are six generating pairs consisting of distinct transpositions and twelve pairs consisting of a transposition and a three-cycle in either order. They all give the top score. Giving priority to the order cannot distinguish these eighteen encodings. Recomputing the transversal list removes the ambiguity at the level of the certificate itself.
\end{rem}

\subsection{Permutation computations used below}

It is useful to describe the precise dependence on permutation algorithms. In an orbit of a point one constructs a transversal by following a search tree under the generators and their inverses. For a stabilizer at the next level, Schreier differences of the form $t_{gx}^{-1}g t_x$ generate, where $t_x$ carries a fixed base point to $x$. A strong generating set keeps these operations polynomial through all levels \cite{FHL,Seress}. Words returned by these calculations can be kept as straight-line products. For an ordered list of distinct values and a permutation group acting on the positions, minimization of its rearrangement needs only successive point stabilizers. Once the least attainable first value is fixed, the possible permutations are a coset of the stabilizer of the corresponding index. Continue in that coset. We use this argument only with distinct values.

For checking simplicity of a proposed permutation group we use the polynomial-time computation of a composition series \cite{Luks}. We check that the group is nonabelian and that the series has just one nontrivial factor. All implementations are fixed once. No witness for a successful computation gains multiplicity from a choice of orbit tree, chain or generating set.

\section{Monotone decisions on ambiguous inputs}\label{sec:positive}
We prove Theorem~\ref{thm:closure}. We may take all queries to a single fixed language by using tags for finitely many languages. The queries and their number are computable without seeing the answer bits. The combining test may depend on the original input.

\subsection{A cancellation with two inputs}

Let $x,y$ be the counts, with positive values among $1,2,\ldots,2^m$ restricted to powers of two. Put
\[
 D=2^{m(m+1)/2},\qquad
 p(X)=\prod_{j=0}^{m}(1-X/2^j)=1-XJ(X)/D.
\]
The polynomial $J$ has integer coefficients. On the allowed positive values $xJ(x)=D$. With a sufficiently large power of two $C$ consider
\[
 D(x+y)+xy\big(C-J(x)-J(y)\big).
\]
If both counts vanish the value is zero. If exactly one is positive the value is $D$ times that count. If both are positive it is $Cxy$. Thus every positive value is a power of two.

The bracket is an unsigned count. Each $J(x)$ expands into a difference of two counts with polynomial witness lengths, by choosing a monomial and guessing witnesses for its factors and a tag below the absolute coefficient. The coefficients have polynomial bit length and are computable by successively multiplying the linear factors. Write $J(x)+J(y)=a-b'$ with $a,b'$ such counts. Choose $C$ to be the size of the binary witness domain of $a$, padding canonically to a known sufficient length. Then $C-a$ counts the strings on which the deterministic verifier for $a$ rejects, and $b'$ is added by a disjoint alternative. This argument takes no complement of an existential decision. The old predicate is evaluated on a specific string.

For polynomially many queries we give a direct construction to control the growth of witness lengths.

\subsection{An arbitrary monotone decision}

Let $k\ge1$ be the number of rows, $c_i$ their counts and $R=\{i\mid c_i>0\}$. For now allow each row a polynomial-time computable polynomial-size list $L_i$ of possible positive counts of polynomial bit length. Empty lists may be augmented by one. We require $c_i\in L_i\cup\{0\}$. Let $h(S)$ be a monotone polynomial-time Boolean decision on subsets of $[k]$, with the original input also available.

Choose a positive integer $D$ divisible by each $\prod_{a\in L_i}a$. Its bit length is polynomial, for example by taking the product over all the lists. When the lists consist of powers of $b$ we may take $D$ a power of $b$. Define
\[
 p_i(X)=\prod_{a\in L_i}(1-X/a)=1-XJ_i(X)/D.
\]
Each $J_i$ has integer coefficients, obtained by subtracting the numerator of $D p_i$ from $D$ and shifting degrees down by one. The degrees, bit lengths and time to obtain the coefficients are polynomial, since the sum of the absolute coefficients of $D p_i$ is at most $D2^{|L_i|}$. Each $J_i(c_i)$ has a uniform signed witness representation with a polynomial length bound $w$ independent of the values of the counts. A signed representation is a deterministic polynomial-time predicate on a fixed-length string with values $-1,0,1$, summed over strings. Use the monomial construction above, with the sign of the coefficient and a distinguished empty tuple for a constant term.

Let $Z$ be a sufficiently large positive integer specified below. For $0\le s\le k$ set $q_s=D^k Z^s$. We claim that the following value is a genuine unsigned count.
\[
 F=\sum_{S\subseteq[k],\,h(S)=1}
 q_{|S|}\prod_{i\in S}c_i\prod_{j\notin S}p_j(c_j).
 \tag{1}
\]
When evaluated, every term vanishes except possibly $S=R$. Indeed, a positive index left outside gives a zero $p_j$, and a negative index included gives a zero $c_i$. It follows that
\[
 F=h(R)\,q_{|R|}\prod_{i\in R}c_i .
 \tag{2}
\]
Empty products equal one.

\subsection{Regrouping and removing the signs}

Expand every $p_j(c_j)$ in (1). Group the terms by the set $T$ of indices supplying a factor $c_i$, counting both the original indices in $S$ and indices added in the expansion. Every surviving group has $h(T)=1$ by monotonicity. Conversely every $T$ with $h(T)=1$ has the term from $S=T$. For $t=|T|$ its entire contribution is
\[
 \left(\prod_{i\in T} c_i\right)
 \left[
 q_t+
 \sum_{\substack{S\subsetneq T\\ h(S)=1}}
 (-1)^{t-|S|}
 \frac{q_{|S|}}{D^{t-|S|}}\prod_{j\in T\setminus S} J_j(c_j)
 \right].
 \tag{3}
\]
The fractions here are integers by the factor $D^k$. Monotonicity is used only in ensuring the leading positive term is always present.

For $t\ge1$ the lower sum inside the brackets has a signed witness domain of size at most
\[
 B_t=2^{k+kw}q_{t-1}.
\]
Indeed use a bit vector for $S$, $k$ strings of $w$ bits, and a tag in $[0,q_{t-1})$. Test the subset and $h$ conditions. Require the tag to be below $q_{|S|}/D^{t-|S|}$ and require zero strings outside $T\setminus S$. Multiply the signs including the displayed sign. Invalid records give zero. All integers used for bounds have polynomial bit length provided $Z$ does. The record domain can be indexed by $[0,B_t)$ by mixed radix, even when a tag range is not a power of two.

Choose $Z\ge 2^{k+kw}$, taking for instance $b^{k+kw+1}$ for the common-base claim. Then $B_t\le q_t$. If the positive and negative records of this sum number $P_t,N_t$, the bracket is
\[
 (q_t-N_t)+P_t.
\]
Count all indices in $[0,q_t)$ except those below $B_t$ decoding to negative records, and separately count all positive records. This is an unsigned polynomial-time test. Indices outside the specified ranges are rejected, including during complementation. For $t=0$ only the leading term occurs.

Finally guess $T$ once, require $h(T)=1$, include one ordinary accepting witness per index in $T$, and use the bracket test. All choices have polynomial length and unique padding. This realizes (1) by (3). For powers of $b$ the product in (2) and both scaling factors are powers of $b$. The case $k=0$ is a deterministic decision. This proves Theorem~\ref{thm:closure}. $\square$

\subsection{Consequences for listed counts}

For $\mathsf{ListP}$, defined in \cite[Section 4]{BHR}, the positive count must lie in a polynomial-size list of positive integers computable in polynomial time from the input. Zero is reserved for negative inputs. Formula (2) proves closure under monotone truth tables with a \textbf{constant} number of queries. Enumerate all possible support sets and choices of positive counts and list the resulting positive values of (2). More generally the proof works whenever the possible products of the selected positive counts are covered by a polynomial-time computable list of polynomial size. One includes all $k+1$ possible scaling factors.

For instance, suppose the positive counts are products of powers of a fixed finite collection of integer bases, each at least two. The bases can also be supplied on the instance, provided their number is fixed and they are common to the rows. The witness bound gives a polynomial bound on each exponent. Enumerate the possible exponent vectors to form the lists. Both $D$ and $Z$ may be taken to be products of powers of those bases. In (2) the aggregate exponents still have polynomial bounds. Thus this restricted form of acceptance is closed under arbitrary polynomial-time positive truth-table reductions. General $\ListP$ lists need not have this product property.

\subsection{Only the highest occupied row is constrained}

Here is a different relaxation. Use polynomially many uniformly specified $\NP$ verifiers, in order of increasing score $1,\ldots,k$. A yes instance has at least one occupied row. Let $h$ be the \textbf{highest} index with positive count. The guarantee is imposed on $c_h$ alone. Counts on all lower rows can be arbitrary, even outside their proposed lists. Equivalently inspect rows in descending score order and require the condition only on the first nonempty one. On a no instance all rows are empty.

\begin{prop}\label{prop:first}
Requiring a power of two at the highest occupied row gives exactly $\EP$. Requiring membership in a polynomial-time supplied polynomial-size list at that row gives exactly $\ListP$. The analogous assertion holds for powers of one supplied base and for products from a fixed number of common bases.
\end{prop}
\begin{proof}
One row gives one implication. For the other, keep the notation $D,J_i,p_i,q_i$ with $Z$ to be chosen again. Consider
\[
 G=\sum_{i=1}^k q_i c_i \prod_{j=i+1}^k p_j(c_j).
 \tag{4}
\]
On a negative input this is zero. On a positive input every summand below $h$ contains $p_h(c_h)=0$, even if other factors are neither zero nor one. The higher terms vanish since their own counts are zero. Thus $G=q_h c_h$. This is a power of two in the first case and belongs to $\bigcup_i q_i L_i$ in the second.

To implement (4), expand it formally and group by the \textbf{largest} contributing index $a$. There is a leading term $q_a c_a$. Every other term comes from some $i<a$ and a subset $U\subseteq\{i+1,\ldots,a-1\}$, with one more nonconstant factor at $a$. After removing $c_a$, its contribution is
\[
  (-1)^{|U|+1}
  \frac{q_i}{D^{|U|+1}}\,
  c_i J_a(c_a)\prod_{j\in U}c_j J_j(c_j).
\]
This is an integer coefficient times a signed product on specified witness strings. In particular no active lower count needs to be a power of two or even to lie on its list.

Take $m$ a common upper bound on the original witness lengths. Use $k$ bits to specify $i$ by a one-hot encoding and $k$ bits for $U$, at most $k(m+w)$ bits for the witness strings, and an integer below $q_{a-1}$ for the coefficient tag. Require unused positions to be zero. Thus $Z\ge 2^{2k+k(m+w)}$ suffices to fit the signed lower sum in $q_a$ slots. Complement its negative records and add its positive records as in the proof of (3). Pair this unsigned bracket with a witness for $c_a$ and sum over $a$. 

\end{proof}

\begin{cor}
The class $\ListP$ is closed under polynomial-time disjunctive reductions, and hence under disjunctions of polynomially many bounded-width conjunctions.
\end{cor}
\begin{proof}
Order the queries arbitrarily and use their verifiers as distinct score rows. Every occupied row respects its list. Apply Proposition~\ref{prop:first} and the bounded-query consequence of the monotone construction.
\end{proof}

\begin{rem}
The role of monotonicity in (3) cannot be removed from that implementation. If a singleton is accepted but a two-element extension is rejected, the coefficient in the group indexed by the extension need not have its positive leading term. Similarly, in (4) it is the factor supplied by the \emph{highest} occupied row that cancels all lower terms. Having some occupied row with a small count is a different promise. Neither argument complements an existential answer.
\end{rem}

\section{Tensor systems and the verification model}\label{sec:input}

Let $k=\F_q$ be given by a binary prime $p$ and a monic irreducible polynomial of degree $e$ over $\F_p$, so that $q=p^e$. We take a list of based spaces $V_1,\ldots,V_d$ of dimensions $n_i$ over $k$. An instance specifies two corresponding lists of arrays in spaces of the form
\[
 V_{i_1}^{\epsilon_1}\otimes_k\cdots\otimes_k V_{i_a}^{\epsilon_a},
 \qquad V_i^+=V_i,\qquad V_i^-=V_i^\vee.
\]
There is one matrix $g_i$ per named space. Its action on a dual occurrence is by the inverse transpose. The comparisons must carry the first list to the second and satisfy the prescribed equations
\[
       \theta_j(g)=\prod_{i=1}^{d}\det(g_i)^{e_{ji}}=\delta_j
              \qquad(1\le j\le v),
\]
where $e_{ji}$ are signed binary integers and $\delta_j\in k^\times$. We charge the full dimensions, each slot and every entry of the dense tables. A tensor with a zero-dimensional factor can be discarded. A scalar must match, and an empty determinant equals one. Reject malformed instances. A scalar identity or a determinant involving only deleted spaces is checked directly.

Let $H$ be the stabilizer of the source in the homogeneous problem, with every $\delta_j$ replaced by one. Put
\[
 \mathcal G=\prod_i\GL(V_i),\qquad
 N=|\mathcal G|,\qquad h=|H|,\qquad n=\sum_i n_i .
\]
Write $X$ for the comparison set. The tensor action and the character identities imply that $X$ is empty or $gH$. Taking no equations gives ordinary isomorphism, and requiring $\det g_i=1$ for all $i$ gives the special-linear version. These are separate applications of the same construction.

The direct sum $V=\bigoplus_iV_i$ gives a faithful based action of $\mathcal G$ on a space of dimension $n$. We always check block requirements on candidate matrices. Membership in $H$ or $X$ is tested by the named tensors and determinant equations. Acting on one slot at a time costs polynomial time by the dense encoding. The integer $N$ has polynomial bit length and is computed by multiplying the formulas
\[
      |\GL_j(q)|=q^{j(j-1)/2}\prod_{i=1}^j(q^i-1).
\]
When $N=1$ the assertions are immediate by evaluating at the identity, with one accepting word in the positive case. Assume henceforth that $N>1$.

\subsection{Verification conventions}\label{sec:conventions}

A computation with a \emph{unique transcript} means that a polynomial-time test checks the claimed computation and that exactly one full transcript passes for the specified input. We shall also use \emph{unique affirmative certificates}. In this second convention a true assertion has one certificate and a false one has none. An affirmative certificate cannot by itself be used to take a branch conditioned on failure. Whenever the verifier has to detect failure, we give a computation for both outcomes.

For example, a complete ordered list of prime factors with multiplicities can be checked for a positive integer of polynomial bit length. This is a unique transcript for all positive integers, using deterministic primality \cite{AKS}. In contrast, the later assertion that an arbitrary matrix lies in the image of a specified simple group needs only an affirmative certificate. We will never branch according to the absence of that certificate.

Auxiliary choices are made in a fixed order. For a subspace we use the reduced echelon basis in agreed coordinates, with a transpose convention for columns. A finite list representing a set is strictly sorted. Every full record is checked against a fixed polynomial bound on its bit length, with one zero padding. Every loop, including on invalid data, has a polynomial clock. The bounds can depend on absolute constants in group structure theorems. No guessed candidate can increase the time bound of the verifier.

\begin{lem}[Counting with certificates]\label{lem:account}
A fixed polynomial-length sequence of uniquely checked operations preserves the multiplicity of any initial record. Signed records permit polynomially many independent products, sums over a polynomial-bit index, and multiplication by a signed integer of polynomial bit length supplied by a unique transcript.
\end{lem}
\begin{proof}
For a deterministic choice with a unique transcript, condition on the complete preceding string. There is exactly one extension, and induction proves the first assertion. For a required affirmative test the same argument discards the record if the test fails. Index a sum by its term. Index a product by a tuple and multiply the signs. An integer weight $a$ is implemented by a tag in $[0,|a|)$ and the sign of $a$, with no tags when $a=0$. All bounds on lengths refer to the expanded record. In particular a long iterated squaring of a count is not licensed by this rule.
\end{proof}

\subsection{Why signed witnesses require care}

A signed sum equal to one on positive inputs and zero on negatives can have an arbitrary number of canceling pairs on both kinds of input. We call a signed representation \emph{supported on positives} if on negative inputs it has no nonzero terms. The support condition concerns a representation of the function. It is stronger than the vanishing of the function. A signed product with a factor supported on positives is itself supported on positives, provided there is a separate copy of the factor in each term of the product. We use this observation when lower-score contributions are eliminated by cancellation.

\section{Converting order information to unsigned counts}\label{sec:conversion}

The following proposition is independent of the structure of matrix groups. A score row is occupied when it has a record, regardless of the signed sum at that row.

Let $H$ be a subgroup of a known ambient group of order $N$, and let $X$ be empty or a translate of $H$. Suppose $N$ is computable in polynomial time with polynomial bit length. Write $h=|H|$. Take $N>1$ and let $\mathcal P$ consist of its prime divisors, adjoining 2 if absent. Let $t=|\mathcal P|$ and $s$ be the binary length of $N$. We require two interfaces.

\begin{enumerate}
\item \textbf{Source.} A signed polynomial range score has highest occupied row of signed mass one, reporting $h$ on every record in that row. Every accepted record reports a positive divisor of $N$. The score calculation is independent of $X$.
\item \textbf{Prime records.} For $\ell\in\mathcal P$ there is an unsigned count $c_{\ell,j}$ at each $0\le j\le s$. There are no records for any $j$ when $X$ is empty, and none with $j>v_\ell(h)$. When $X$ is nonempty,
\[
                    c_{\ell,v_\ell(h)}=(h/\ell^{v_\ell(h)})^2 .
\]
There is no lower row requirement besides the length bound and absence on negatives.

\end{enumerate}

\begin{prop}[Conversion]\label{prop:conversion}
Suppose both properties hold uniformly, with known polynomial length bounds and with a uniquely verified complete factorization of $N$. Then the conclusions of Theorems~\ref{thm:tensors} and \ref{thm:order} about the counts and statistics hold for the decision $X\ne\varnothing$.
\end{prop}

For the tensor application we construct the prime records in Section~\ref{sec:records} and the source records in Sections~\ref{sec:cores}--\ref{sec:optimal}. Their score ranges can be quite different. We first prove the proposition.

\subsection{A signed statistic with support on positive inputs}
Write $u_i$ for the signed mass of the source records at score $i$. For any polynomial-bit statistic $g$ of the reported divisor, including one evaluated with uniquely checked factorizations, let $v_i(g)$ be the same mass weighted by $g$ at that divisor. Then
\[
                 \mathcal S(g)=\sum_i v_i(g)\prod_{k>i}(1-u_k)=g(h).
\]
The highest occupied row has signed mass one and all its records report $h$. The factor for that row kills every lower summand and the higher rows are empty. Each product expands by choosing a term independently in each factor. Its word length is polynomial even with many canceling words. No test of emptiness is needed.

For each divisor $d\mid N$ put
\[
             w_\ell(d)=(d/\ell^{v_\ell(d)})^2 .
\]
These integers have gcd one. Any common prime must divide $d$, and the entry indexed by that prime omits it. This also works for $d=1$ and for just one ambient prime. Fix a deterministic extended Euclidean calculation of coefficients $z_\ell(d)$ such that
\[
                    \sum_{\ell\in\mathcal P} z_\ell(d) w_\ell(d)=1.
\]
Their bit lengths are polynomial. In the successive two-term calculation each step multiplies earlier coefficients by numbers of $O(s)$ bits and there are at most $s+1$ steps.

For a polynomial-bit statistic $B$ as above use the signed sum
\[
 \mathcal T(B)=
 \sum_{\ell\in\mathcal P}\sum_{j=0}^s c_{\ell,j}
       \mathcal S\!\left(d\mapsto
                B(d)z_\ell(d)[v_\ell(d)=j]\right).
\]
Every term contains an actual unsigned prime record. Thus on a negative input \textbf{both signs have empty support}. On a positive input only the correct prime rows contribute to the sum, which equals $B(h)$ by the displayed gcd calculation. The prime records are never complemented here. In particular this proves a supported decision gap directly with $B=1$.

This step would fail if we replaced $c_{\ell,j}$ by a count of all comparisons alone. For example if $h$ has two distinct prime divisors, summing multiples of $h$ cannot give one. Removing each primary part separately before forming the signed combination is essential.

\begin{ex}[A stabilizer of order twelve]
Suppose the ambient prime list is $2,3,5$. The three relevant squared indices are $9,16,144$. The first two satisfy $9\cdot9-5\cdot16=1$. Their product with the third is $12^4$. Thus the same three counts support both an exact signed combination and an unsigned product with a predictable odd factor. Neither calculation requires the number of Sylow subgroups as an input.
\end{ex}

\subsection{An unsigned count with known scale}
Combine one unsigned record for each prime, put $d=\prod_{\ell}\ell^{j_\ell}$ and score by $\Omega(d)=\sum_\ell j_\ell$. The product divides $h$. On positives the highest score is $\Omega(h)$ and it forces the unique valuation vector. Its mass before adding tags is
\[
              \prod_\ell w_\ell(h)=h^{2(t-1)} .
\]
The factorization of $N$ can be included once per combined record. Set $D=N^{2s}$. Give a record $D/d^{2(t-1)}$ tags at every score, an integer since $t-1\le s$. This makes the highest row have exactly $D$ words. No bound by $D$ is needed on the other rows. On negatives no row has a word.

Let $c_i$ count combined words of score $i$ after padding to a fixed polynomial binary length $m$ known independently of the factorization. Start with a one-element domain and no accepted words, $U_{-1}=1,F_{-1}=0$. For $0\le i\le s$ set
\[
 U_i=D b^{m+1} U_{i-1},\qquad
 F_i=D F_{i-1}+c_i(U_{i-1}-F_{i-1}).
\]
A domain element adds one tag in $[0,D)$ and $m+1$ base-$b$ digits to a shorter domain element. Accept either all zero digits with the shorter element accepted, or first digit one, tag zero, remaining digits a binary score-$i$ word and the shorter element rejected. Verify every domain constraint before complementing. The test calls the shorter predicate only once. The highest occupied row $i_*$ gives $F_{i_*}=DU_{i_*-1}$ independently of all earlier counts. Later rows multiply by $D$. Hence $f=F_s$ vanishes on negatives and on positives is
\[
     Q b^{e(h)},\qquad Q=D^{s+1},\qquad e(d)=(m+1)\Omega(d),
                    \qquad e(h)\le L=(m+1)s .
\]

The recurrence grows by a factor of $D$ even at higher unoccupied rows. This accounts for the exponent $s+1$ on $D$, independent of the optimum. The exponent of $b$ still depends on the optimum. The next step uses its complement to a known upper bound.

\subsection{Removing the scale}
A second short use of the source score removes the integer $Q$ from the count. Write
\[
 a_+-a_-=\mathcal T(d\mapsto b^{e(d)}),\qquad
 z=\mathcal S(d\mapsto b^{L-e(d)}),\qquad K=Q b^L.
\]
The two $a$ counts are unsigned and vanish individually on negatives. On positives $fz=K$. The upper bound $L$ is valid on every source record because its divisor divides $N$. Form $za_-=u-v$ with $u,v$ unsigned counts using independent records and the prescribed signs.

Choose $T$ equal to a binary witness length bound for $u$ with canonical padding, plus the bit length of $Q$ plus two. Write $b^T=CQ+r$ with $0\le r<Q$. Then $C$ exceeds the entire padded binary domain of $u$. The choice is acyclic since $u$ was defined without $T$. The final verifier counts
\[
                   r a_+ +(K-r)a_- + f\big((C-u)+v\big).
\]
All coefficients are nonnegative. The complement $C-u$ is implemented on $[0,C)$ by rejecting just the successful words of $u$ embedded there. Unused indices count. Disjoint tags give the three summands. On negatives they vanish separately. On positives their sum is
\[
        r(a_+-a_-)+Cf+(K-fz)a_-=(r+CQ)b^{e(h)}=b^{T+e(h)} .
\]
In particular $b=2$ gives $\EP$. The proof takes no quotient of a witness count and uses no closure of $\EP$ under oracle access. The required complete factorization is verified within the binary words. This proves Proposition~\ref{prop:conversion}. \hfill$\square$

\subsection{Size and support of the final test}

There is a small subtlety about the choice of the exponents. The combiner needs a polynomial-time numerical bound even if the actual transcript lengths depend on the factorization. The length $s$ bounds every exponent vector length, the number of distinct primes and the sum of their multiplicities. Fix the original row length $m$ from their worst polynomial bounds with the stated padding. The bit lengths of $D$ and $Q$ are $O(s^2)$ and $O(s^3)$, respectively. The bit length of $K$ is $O(s^3+L\log b)$. The signed statistic for $z$ and both signs of the statistic for $a_+-a_-$ now have fixed polynomial witness bounds. In the product $za_-$ we use a new copy of each record. A worst-case sum of their length bounds is enough to choose $T$. There is no call to the final verifier inside the definition of an earlier bound.

Every branch of the final test has an affirmative factor, either a record for one of the $a$ counts or an accepted word for $f$. Even if the large complement produces many words on a negative instance, those words are paired with the empty support of $f$. On positives the coefficients $r$ and $K-r$ are nonnegative since $0\le r<Q\le K$. No extraction of a digit of an unknown count occurs in the conversion.

\begin{cor}\label{cor:scale}
With only the prime records of Proposition~\ref{prop:conversion}, nonemptiness is in $\ListP$.
\end{cor}
\begin{proof}
Use $b=2$ and output the $s+1$ possible positive values of $f$, indexed by $\Omega(h)=0,\ldots,s$. The scale and this list depend only on $N$ and the fixed polynomial bounds.
\end{proof}

\section{Finite fields and scalar constraints}\label{sec:arithmetic}

The next three sections supply local algorithms needed on both sides of the conversion. The aim is to count orbits without counting a choice of basis or a choice of solution to an auxiliary equation. Our field and section arguments develop the methods of \cite[Sections 2, 6, 7, 9 and Appendix A]{Ganz}. We use standard facts on finite fields as in \cite{LN}.

\begin{lem}\label{lem:scalar}
Given an explicit product of finite fields acting on named spaces, one can check the feasibility of simultaneous monomial equations on its units and count their solutions with a unique transcript. The equations may use embeddings into explicitly bounded extension fields and norm maps. On a nonempty fiber, constancy of another such monomial and its constant value admit the same type of verification. The assertion uses the degrees of individual fields and maps, without charging a common splitting field for all the equations.
\end{lem}

\subsection{Representations and compatibility}

Write $k=\mathbb F_{p^e}$, $q=p^e$, and let $n$ be the sum of the named dimensions. Validate the prime by deterministic primality testing and the dense field polynomial by the finite-field irreducibility test. For a monic degree-$d$ polynomial over a field of size $Q$, test divisibility into $X^{Q^d}-X$ and coprimality with $X^{Q^{d/r}}-X$ for every prime $r\mid d$. The first polynomial is squarefree and contains exactly the irreducibles with degrees dividing $d$. The exclusions leave only degree $d$. Modular powering suffices. The positive degree $d$ is explicit.

For each required integer or polynomial factorization, check a strictly sorted complete list of distinct prime or monic irreducible factors with positive multiplicities and the product, restoring the leading coefficient for polynomials. Bound multiplicities by bit length or degree before multiplying. The empty product covers one. Treat the zero polynomial separately. Use a fixed traversal order, fixed basis and pivot rules, canonical encodings and zero padding. A failed auxiliary certificate invalidates the entire branch. In particular it cannot be used to certify that an earlier candidate failed a test. With these rules an adaptive calculation has exactly one transcript by induction on its calls, including all the failures before a first successful choice. Flatten vector bases and multiplication tables at each extension so field operations cost polynomial time in the current degree and $\log p$.

For a finite-dimensional commutative unital algebra over a field of size $Q$, injectivity of $Q$th powering tests reducedness. Indeed a nonzero nilpotent is killed by some iterate, and a reduced algebra is a product of fields. In a reduced algebra the fixed space has one base-field coordinate per factor. Simultaneously split the multiplication operators of an echelon basis of the fixed space by the certified factorizations. The basis separates the factors, hence the nonzero common eigenspaces are exactly the field ideals. The projections of the unit give their identities. Tensor products of finite fields over a common subfield are reduced by separability.

For a nondefining prime $\ell\le n$ put $a=\max_{1\le i\le n}v_\ell(q^i-1)$. If $a=0$ the only subgroup in question is trivial. Otherwise a root of the first irreducible factor of $\Phi_\ell$ followed by successive $\ell$th roots gives a primitive root of order $\ell^a$. At each step take the first factor of $X^\ell-\zeta$ and use its quotient field with the residue class of $X$, or the actual root for a linear factor. Each new root generates the preceding one by powering. If $\ell^a\mid q^i-1$, every intermediate degree \textbf{divides} $i$. The final field has primary unit order exactly $\ell^a$, since its degree is itself at most $n$. This justifies primary normalization of arbitrary nonzero leaf coordinates in that field. For larger polynomially bounded representation dimensions use the dimension of the actual or padded representation in this argument.

\subsection{Supplying and coordinating field models}

Choose a polynomial upper bound on all absolute degrees needed in a comparison, including intermediate fields used as labels. Construct compatible models by prime powers up to that bound, using the same bound for source and target. Only the prime powers and the requested composite degrees need be built.

For the prime $p$ construct each next degree-$p$ extension by $X^p-X-c$ with $c$ the first vector of an ordered $\mathbb F_p$-basis having nonzero absolute trace. Such a vector exists since the trace polynomial on a degree-$d$ field is nonzero of degree $p^{d-1}<p^d$. Frobenius over the current field translates a root by this nonzero trace and has orbit length $p$. Here $p$ is at most the degree bound.

For a prime $b\ne p$ and maximal required $b^a$, set $h=b-1$ for odd $b$ and $h=2$ for $b=2$, and $v=v_b(p^h-1)$. Use the preceding root tower over $\mathbb F_p$ to reach order $b^{v+a}$. The resulting degree divides $hb^a$ and is divisible by $b^a$. Indeed
\[
 v_b(p^{hj}-1)=v+v_b(j)
\]
by binomial expansion, using $p^2\equiv1\bmod 4$ in the even case. Apply this first to $j=b^a$ and then to the degree itself. Take the subfield fixed by $p^{b^a}$ powering and the lower prime-power subfields by nested fixed spaces. The intermediate degrees are at most $hb^a$, and the number of roots taken is polynomial in $h\log p+a$.

Tensor the prime-power pieces in a fixed order over $\mathbb F_p$ for each requested degree. Coprime degrees are linearly disjoint. The inclusions for divisibility commute because they are the inclusions in the nested factors. The intersection of two models has the gcd degree, as seen by placing the individual towers compatibly in an algebraic closure for the proof. No computation uses the composite of all degrees. Identify a presented field with its model by the first factor of their tensor product over $\mathbb F_p$, using the two inclusions as isomorphisms onto the factor. In these models an embedding from degree $d$ to a multiple is standard inclusion after a unique $p^j$ twist modulo $d$, found by comparing bases. If a power lands in the smaller subfield, descend by \textbf{undoing} the twist of the given inclusion on that subfield.

Fix the identification of $k$ once. For geometric labels on an extension $E/k$, adjust the initial identification by the first prime-field Frobenius power giving the fixed restriction on $k$. Restriction of Frobenius powers to $k$ is surjective onto its automorphisms. The remaining positions are the $[E:k]$ twists by $q$-powers. Transport on labels compares two maps in a common model of the least common multiple degree, at most the product of the two degrees. In particular the numbering assigned to a source label does not change when a target is appended. In a calculation concerning prime-linear maps, keep the actual prime-field offsets of the two inclusions, even when their restrictions to $k$ differ.

\begin{ex}[A field embedding in a character]
Take a factor $E=\F_{q^2}$ with the identity and the $q$-power embeddings. In $E\otimes_k E$ one may use the two coordinates $x\otimes y\mapsto(xy,xy^q)$. On a primal and a dual occurrence of a scalar $t\in E^\times$ the two multipliers are $1$ and $t^{1-q}$. The first coordinate imposes only an equality of entries. The second can impose a nontrivial equation. Treating the two copies as one scalar in both coordinates would lose that equation.
\end{ex}

\subsection{Weights on tensor coordinates}\label{sec:scalar}

Let $A=\prod_j E_j$ be a prescribed commutative reduced unital algebra of block matrices. Decompose each block by the idempotents and choose an ordered basis of each summand over its field by greedily extending independent vectors. One variable $x_j\in E_j^\times$ acts on every copy of that field. On a dual copy use the identification $a\mapsto(z\mapsto\operatorname{Tr}_{E_j/k}(az))$. The trace pairing is nondegenerate by the trace polynomial argument and invertibility of multiplication by a nonzero element. Thus the dual multiplier is $x_j^{-1}$.

Distribute over the choices of copies in a tensor and split each resulting product of fields \textbf{over $k$}. On each field factor the action is by the product of the images of the slot multipliers. Distinct occurrences of the same variable can have different embeddings and signs. Matching two coordinates requires matching zero patterns, then the equation with right side equal to target divided by source if nonzero. For a named vertex with $m_j$ copies of $E_j$ the determinant is
\[
 \prod_j N_{E_j/k}(x_j)^{m_j},\qquad
 N_{E_j/k}(x_j)=x_j^{(|E_j|-1)/(q-1)}
\]
with the value interpreted through the specified embedding of $k$. Multiply the powers for each prescribed determinant equation in $k^\times$. Signed exponents use inversion and binary powers. The calculation never forms a tensor product indexed by a long determinant equation.

\subsection{Solving the equations and evaluating constant characters}

Consider any such system with additional local monomials to test for constancy. Include all variable, row and test fields. For each prime $s$ occurring in their multiplicative orders let $m_d$ be the $s$-part of $p^d-1$ and $M=s^a$ the largest $m_d$, attained at $d=f$. Component extraction in a degree-$d$ field uses powering by an integer congruent to one modulo $m_d$ and zero modulo $(p^d-1)/m_d$. A primary element lies in the intersection with the degree-$f$ model since
\[
 m_d\mid \gcd(p^d-1,p^f-1)=p^{\gcd(d,f)}-1 .
\]
Move it through this intersection into $\mu_M$ in that model. Conversely all elements of $\mu_{m_d}$ there come from the degree-$d$ field. The moves commute with powering, so the Frobenius offsets enter the exponents by the compatible embedding convention. Component extraction commutes with each homomorphism, by uniqueness of primary parts. This proves that the problem separates over the primes even for rows landing in proper subfields.

For a variable from degree $d$, use $y^{M/m_d}$ with $y\in\mu_M$. The substitution is onto with constant fiber $M/m_d$, also when $m_d=1$. Let $D$ be the resulting matrix of exponent rows over $\mathbb Z/M$. With invertible row and column operations form
\[
                      U D V=\operatorname{diag}(s^{j_1},\ldots,s^{j_r},0,\ldots).
\]
In the unprocessed rectangle scale a nonzero entry of least valuation by the inverse of its unit part and bring it to the first position. It divides every entry there, so multiples clear the column and row. The process also works for rectangular matrices. Apply $U$ multiplicatively to the right sides and make the substitution on variables given by $V$. A pivot equation with right side $c$ has $s^j$ solutions exactly if $c^{M/s^j}=1$, by cyclicity. Require all zero rows to have right side one. On feasibility the number of original primary solutions for $t$ variables of degrees $d_i$ is
\[
 \frac{M^{t-r}\prod_{i=1}^r s^{j_i}}{\prod_{i=1}^t(M/m_{d_i})}.
\]
This is a division of known integers by the fiber just proved. Multiply over primes, with empty product one after checking zero patterns.

On a nonempty fiber a test row $w$ after primary substitution is constant exactly if $wV$ vanishes on the homogeneous diagonal kernel. This requires divisibility by $s^{j_i}$ in pivot positions and zero elsewhere, since the kernels there have orders $s^{j_i}$ and $M$. Equivalently $wV=zUDV$ for a computable $z$, so $w=(zU)D$. Its value is obtained by multiplying original primary right sides with exponents $zU$, then restoring any known constant. Descend each value through the intersection for the test field and combine its primary components. The proof uses the abstract cyclic structure only. No choice of a generator of any large unit group is encoded.

For a norm to a subfield in a further embedding, first use the ordinary norm exponent in the source. The image then belongs to the indicated subfield. Undo the twist of its inclusion and apply the twist of the final embedding. Negative exponents are interpreted in unit groups. This reduces the claimed operations to those just described.

\subsection{Explicit size bounds}

Validate the slot lists and dimensions first. A tensor with a zero-dimensional slot has zero-dimensional data space and contributes no constraint. A zero-dimensional determinant equals one. An order-zero tensor is a fixed scalar. For each remaining table of size $D=\prod_i n_i$, the sums of the dimensions of the distributed summands are exactly $D$, and every local tensor product has degree at most $D$ over $k$. Every partial product also has degree at most $D$. Repeated one-dimensional slots cost their listed length. For two local components of tables of lengths $D,D'$ the tensor product for a prime-linear Hom space has degree at most $e^2 DD'$ over $\mathbb F_p$. Summing over pairs is bounded by the square of the total prime-field data dimension. Every integer $p^d-1$ used in the preceding calculation has $O(d\log p)$ bits. There are at most polynomially many primes in the certified lists. The substitutions, operations modulo $M$, primary counts and fiber denominators all have polynomial bit cost. These bounds permit arbitrary explicit arity.

These constructions prove Lemma~\ref{lem:scalar}. The only integer factors ever supplied are complete sorted factorizations verified as in Section~\ref{sec:conventions}. A feasibility test producing a negative answer still has its unique transcript, because every preceding arithmetic call has one.

\section{Lifting through flags}\label{sec:flags}

\begin{prop}[Graded sections]\label{prop:flags}
Fix flags on the named spaces on both sides with matching dimensions. On the source grades let $A$ be a commutative reduced unital algebra of block matrices. Specify an invertible graded map $r$ to the target grades. The number of graded maps in $rA^\times$ lifting to actual comparisons has a unique-transcript computation. One can specify the successful parameters by monomial equations, and for any given successful parameter compute a lift with the same verification convention. The order of the source stabilizer acting trivially on all grades is also available.
\end{prop}

\subsection{The coordinate change}

Choose splitting matrices $S_v,T_v$ whose columns are the source and target adapted bases in the original named coordinates. Let $U$ be the group preserving the source flags and acting trivially on their grades, written in adapted coordinates. Let $A$ be a commutative reduced unital graded block algebra on the source and $r$ an invertible graded reference to the target, in the adapted bases. The following procedure counts graded maps in $rA^\times$ admitting a comparison lift, produces monomial equations defining the successful parameters, and realizes the lift for a specified successful parameter.

Write $S,T$ for the tuples of splitting matrices. Every lift in question has the form
\[
 g=T r u t S^{-1},\qquad u\in U,\quad t\in A^\times.
\]
Indeed the graded diagonal action normalizes the strict triangular kernel. Express the source table as $x=S^{-1}\cdot x_{\rm src}$ and the pulled-back target as $y=r^{-1}T^{-1}\cdot x_{\rm tgt}$ with the given tensor actions, including the inverse transpose on dual slots. For each character $\theta$ with target $\delta$ impose
\[
             \theta(t)=\delta/\theta(T r S^{-1}).
\]
Here $\theta(t)$ uses the product over grades of each named space, since $\det u_v=1$. This equation applies also for distinct flags with the same dimensions. In the self case with $T=S$ the basis determinants cancel. The remaining question is whether $utx=y$.

For example, over $\F_3$ let $S=I_2$ and let $T$ interchange the two basis vectors. With $r=I_2$ and a determinant-one target, the required determinant on the parameter is $-1$. Forgetting the basis changes would impose $+1$. We include the basis factors before any count is taken.

\subsection{The strict triangular kernel}

Write $U=1+J$ for the strictly block triangular algebra in those coordinates. Assign levels in reverse flag order on primal blocks and the opposite order on dual blocks, shifting the minimum to zero in either case. Both $u-1$ and its analogue for the contragredient action strictly raise levels on their respective slots, by the triangular inverse formula and transpose. Give tensor coordinates the sum of their slot levels. Expanding the product action shows that $u-1$ raises levels on the entire data space $W=\bigoplus W_i$. For slots indexed by $i_1,\ldots,i_a$ the spread is at most $\sum_{j=1}^a(n_{i_j}-1)$, counting repetitions. The diagonal algebra preserves the grading and its units normalize $U$.

Write $U_i(x)$ for the subgroup fixing the table below level $i$. On it
\[
 d_i^x(u)=(ux-x)_i,\qquad D_i^x=\operatorname{im}d_i^x
\]
gives an additive homomorphism with kernel $U_{i+1}(x)$. Indeed $u(vx-x)$ agrees with $vx-x$ through level $i$ when $v$ fixes all earlier levels. All displacement subspaces here are over $\mathbb F_p$.

Refine the successive powers of $J$ by a prime-field complete flag. For successive terms $I>I'$ one has $JI+IJ\subseteq I'$. Consequently $(1+I)/(1+I')$ is additive of order $p$, and ordered lifts of the consecutive basis positions give unique ordered products with exponents from zero to $p-1$. To intersect a subgroup in such coordinates with the kernel of a map to $\mathbb F_p^+$, take the last lift of nonzero image. Clear the images of earlier lifts by right multiplication by powers of this lift and remove it. If all images vanish do nothing. Surviving first positions are unchanged. Ordered products of the survivors are distinct by the first position of difference and lie in the kernel. In the nontrivial case their number has dropped by exactly $p$, hence they exhaust the kernel without any further closure assumption. Apply this to successive prime coordinates of each displacement. Generator images span $D_i^x$, and solving a linear system with free coordinates zero followed by the ordered products gives a fixed lift of any requested displacement.

This computes $|H\cap U|$ for the stabilizer on the source by exhausting all levels. For a prescribed $t$, start with $tx$ and correct it to $y$ one level at a time. With lower levels equal, admissible next corrections are exactly those attained by the displacement space of the current table. Keep the product of the chosen corrections to return an actual lift. A different successful correction at one step differs on the left by an element fixing the updated table through that step. Thus no later possibility is lost. In the order proof the tested equality $H\cap U=P$ ensures that all lifts of a given graded element act identically on coarse quotients, since $P$ acts trivially there. No extra word is needed to specify that action.

\subsection{All graded parameters at once}

Maintain separate tables $x,y$ obtained by changes in $U$. Let $C_i$ be the set of parameters satisfying the determinant conditions and sending the current $x$ to $y$ strictly below $i$ by $t$ alone. The induction invariant is that this also describes precisely the parameters admitting a lift through those earlier levels. This holds initially. Each change $x'=u_x x,\ y'=u_y y$ preserves liftability with the same parameter, even on any truncation, because the new unipotent correction is
\[
             u_y u (t u_x^{-1}t^{-1}).
\]
The reverse change gives the converse.

Stop if $C_i$ is empty. It is given by monomial equations, so write $C_i=t_0 B$ with $B$ a subgroup of $A^\times$ for the proof. For $t\in C_i$,
\[
 tD_i^x=D_i^y,\qquad
 \text{liftability through level }i\ \Longleftrightarrow\
 y_i-tx_i\in D_i^y .
\]
Indeed if two tables agree below $i$, their difference starts in level $i$, so every $u-1$ kills that difference through level $i$. They have the same subgroup and displacement map at this step. Also $t$ conjugates the subgroup for $x$ to the one for $tx$ and transports its displacements. In particular $B$ preserves $D_i^x$.

Take a fixed prime-linear projection $P$ onto $D_i^x$. Average its conjugates under $B$ to obtain $P_x$ and set $P_y=t_0P_xt_0^{-1}$. The order of $B$ is prime to $p$. Each conjugate maps into $D_i^x$ and fixes it pointwise, hence the average is still a projection onto it. The other projection is onto $D_i^y$, and $P_y t=tP_x$ throughout $C_i$.

To compute these projections without a representative or generators, decompose $W_i$ into the field-coordinate summands of Section~\ref{sec:scalar}. Between two such summands $E,F$ use
\[
 F\otimes_{\mathbb F_p}E \longrightarrow \operatorname{Hom}_{\mathbb F_p}(E,F),
 \qquad a\otimes c\longmapsto (z\mapsto a\,\operatorname{Tr}_{E/\mathbb F_p}(cz)).
\]
Trace duality gives an isomorphism. For input multiplier $\lambda$ and output multiplier $\mu$, conjugation acts by $\mu\otimes\lambda^{-1}$. On each split field factor this is a monomial weight with the two actual embeddings. The average retains precisely the weights trivial on $B$ since a nontrivial character sums to zero by translating the sum. Triviality on $B$ means constancy on $C_i$. Lemma~\ref{lem:scalar} gives this test and its value. Keep the retained coordinates of $P$ for $P_x$ and multiply those by the respective constants for $P_y$. In particular projecting only in the space of $k$-linear maps could discard necessary coordinates.

Use the displacement lifts to change $x$ by $-P_xx_i$ and $y$ by $-P_yy_i$ in level $i$, fixing all earlier levels. The new difference is
\[
                 y'_i-tx'_i=(1-P_y)(y_i-tx_i).
\]
It vanishes precisely for the liftable parameters. Impose its vanishing by matching zero patterns and adding scalar equations for the updated tables. This proves the invariant at $i+1$. At the end the variable tuples correspond bijectively to the successful graded maps. No unipotent choices occur in this count. Each step adds at most one equation per field coordinate of that level and keeps the same variables. The procedure therefore has polynomial cost also for prescribed refinements with no Sylow property.

\subsection{Two uses of the section test}

To make the order assertion explicit, at any level the order of the remaining stabilizer drops by the size of the displacement image. This size is $p^{\dim_{\F_p}D_i^x}$. Starting with the order of $U$, or keeping the surviving lifts in the complete flag, gives the same result. To obtain a particular lift one starts again from the original tables and uses the specified parameter, so the independent changes of the two tables in the counting argument create no ambiguity. This completes the proof of Proposition~\ref{prop:flags}.

In the special case of a single grade per named space, $U=1$ and the result tests ordinary intersections with a translate of $A^\times$. For a self-comparison with refined flags, let $B$ be the subgroup preserving the flags and $\pi$ the projection to the diagonal blocks. The proposition counts the elements of
\[
             G_0\cap rA^\times,\qquad G_0=\pi(H\cap B).
\]
Taking $A=k\,1$ alone need not test membership of $r$, because a scalar correction may be possible. Instead, for membership use the \emph{prescribed} parameter $1$ with reference $r$. The distinction is useful for certifying generators of subgroups of $G_0$.

\begin{rem}[A two-level displacement]
Suppose the lowest level is a copy of a space $W_0$ and the second is $W_1$. Write $x=(x_0,x_1)$. If the strict group acts by
$(x_0,x_1)\mapsto(x_0,x_1+A x_0)$,
with $A$ in an additive space, then the displacement at the second level is precisely the evaluation space $\{A x_0\}$. Once $t x_0=y_0$, the second equation is a congruence modulo $\{A y_0\}$. The projections above make this a literal equality on two adjusted vectors for all feasible $t$ at once. In later levels a correction on a lower coordinate affects the remaining coordinates. This is why one updates the whole table before computing the next displacement.
\end{rem}

\section{Prime-power subgroups and multiplication orbits}\label{sec:primes}

The next construction is a version of the prime-subgroup coding in \cite[Section 5]{Ganz}. We give details because both the uniqueness of the subgroup encoding and the ability to remove right factors from other objects are essential to the proof. For background on finite linear groups of prime-power order see \cite{CR,Isaacs}, and for the algorithmic setting of solvable matrix groups see \cite{LuksSolv}.

\begin{prop}[One code and one representative]\label{prop:codes}
Let $T$ be a subgroup of prime-power order $\ell^j$ in a product of general linear groups on an explicit direct sum over $k$. Suppose that $\ell=p$ or that $\ell$ is bounded by a fixed polynomial in the input length. There is one verified code for $T$ with a generating list, its order, membership tests and a rule for selecting one element of each set $gT$. From a list of generators in the overgroup used in the code, compression and subgroup arithmetic in that overgroup have unique transcripts.
\end{prop}

\subsection{Digits and pivots}
Work on explicit blocks of total dimension $d$. Use the defining prime or a nondefining prime $\ell\le d$. In applications with another polynomial cutoff extend the matrices by a fixed identity summand to reach $d\ge\ell$ in the latter case. Require the original block form on every proposed group element. Padding is unnecessary at $\ell=p$.

Suppose an explicit overgroup $W$ has a descending chain $W=W_1\ge\cdots\ge W_{h+1}=1$ with each $W_i$ mapping onto $\mathbb F_\ell^+$ with kernel $W_{i+1}$ and a fixed lift of one. Read ordinary digits by removing the corresponding powers of those lifts on the left. Right multiplication by an element of $W_i$ preserves the first $i-1$ digits and adds its image to digit $i$. This uses the homomorphism on $W_i$ alone. Two strings agreeing through $i-1$ have quotient in $W_i$ with digit the difference at $i$.

Record one subgroup generator per nonzero successive image, with leading digit one and zeroes at every later occupied digit. Such a representative exists by right clearing in increasing order. Two such representatives for the same pivot would first differ at an unoccupied position, impossible since their quotient belongs to the subgroup. Reject a generator outside $W$. Sift by removing powers of pivot generators on the left, requiring identity remainder. Check the $\ell$th powers of pivot generators and their pairwise commutators. Descending through the pivots proves closure. For pivot $i$ these tests on its power and its commutators with later generators start in $W_{i+1}$, so a successful sift puts them in the group already established at later pivots. This group is normalized by the new generator, and the leading digit proves the index is exactly $\ell$. Thus the product order, sifting and the assertion that no pivot was omitted follow. For compression from a list in $W$, insert normalized nonsifting remainders, restarting the list and closure checks upon insertion. Every insertion consumes a position. Clear later pivots again at the end. All removal and insertion powers use binary exponentiation.

In particular, verifying that a conjugation preserves a coded subgroup requires only testing its effect on the recorded generators. Inclusion implies equality by equality of orders. When compressing, the list obtained by inserting a first missing digit generates the same group together with the unprocessed generators. An insertion made in response to a failed closure test uses an element of the group already generated. Thus once every input sifts and the closure tests pass, the output is exact.

\subsection{The defining prime}
For $\ell=p$, take on each block the flag of successive full fixed spaces on quotients. A nonzero quotient has a nonzero fixed vector by counting orbits of the $p$-group. Extend bases by first independent echelon vectors. Use upper unitriangular $W$ in these bases. Entries by increasing superdiagonal distance and prime-field coordinate give the chain, since cross terms use shorter distances. Guess and then recompute the flags and bases from the verified generators. For a right orbit $gW$, express the source columns in the adapted bases. Reduce each column by its predecessors to vanish on their first independent rows. Those rows depend only on the preceding column space and restriction is an isomorphism there. This gives one element $r$ of $gW$, even for binary $p$ of arbitrary size.

Here a flag supplies coordinates for the source. One uses the same adapted bases on both sides for matrices in the overgroup. For a general $g$ it is enough to change its column coordinates on the right. Reducing the later columns uses the whole preceding span, so it is independent of which linear combination of earlier columns has been added. Returning to the original coordinates gives a fixed representative of $gW$.

\subsection{Other polynomially bounded primes}
For $\ell\ne p$, put $a=\max_{i\le d}v_\ell(q^i-1)$. If $a=0$ the only group is trivial and its right orbits are singletons. Otherwise adjoin a primitive $\ell$th root by the first irreducible cyclotomic factor and then successively take $\ell$th roots by first factors until order $\ell^a$. Each last root generates the whole tower over $k$ and has degree dividing an index attaining the maximum. The final field $L$ has degree at most $d$ and its primary scalar group $C$ has order exactly $\ell^a$. All eigenvalues of elements of the given rational $\ell$-group $T$ are in $L$, including on subspaces fixed setwise by a subgroup.

Decompose each block over $L$ into absolute isotypic spaces. Over the closure the span algebra is a product of full matrix algebras by semisimplicity. The traces on single simple modules distinguish the factors, as a matrix unit separates any two trace functions on the span. The traces lie in $L$ by the eigenvalue bound. Hence Frobenius fixes the primitive central projectors, recovered by splitting the center of the span. This argument avoids using a trace multiplied by a possibly zero multiplicity in the field.

On a parent carrying an isotypic action of its stabilizer $J$, let $b$ be the simple dimension. If $b>1$, a central element of order $\ell$ in the nontrivial projective image of $J$ lifts to a nonscalar operator $u$ with scalar $\ell$th power. Its span is a conjugation eigenline with character in the $\ell$th roots. The character is nontrivial by irreducibility on the simple factor. Find all such joint spaces in the span algebra on the parent by successive intersection with conjugation eigenspaces of the generators. At each step the retained spaces are in direct sum by refinement, even for noncommuting operators. Each final nonzero space has dimension one by the intertwiner lemma on the single simple factor. The normalized operator on each such line has scalar $\ell$th power. Use the first nonscalar line splitting over $L$, testing the polynomial for that power of degree $\ell$. The lift $u$ ensures existence. The $\ell$ distinct eigenspaces are permuted by rotations in the order specified by a fixed primitive root. The action is transitive by the nontrivial character. Each child has simple dimension $b/\ell$ with the same multiplicity. A proper nonzero invariant subspace in that simple eigenspace would give a proper submodule of the original simple module by taking its translates.

Here are details of the projective-image argument. On a simple constituent of dimension $b>1$ the image cannot consist of scalars. Its quotient by scalars is an $\ell$-group with nontrivial center. A central projective element of order $\ell$ has a lift $u$ in the actual group. Conjugation multiplies $u$ by an $\ell$th root of unity since $u^\ell$ is scalar. If all multipliers were trivial, Schur's lemma would make $u$ scalar. A nontrivial multiplier generates the order-$\ell$ group of roots, and its powers take one eigenspace through a full orbit of length $\ell$. The same proof over the algebraic closure, without a complexity assertion, shows that any nonabelian $\ell$-subgroup away from the characteristic has a constituent of dimension at least $\ell$ in a faithful representation. We use this last assertion also for very large primes.

The splitting used by the algorithm must be intrinsic to $T$. At a node only those conjugation eigenlines that split over the chosen field are eligible. The lift just discussed is defined over that field and its eigenvalues are there. Normalizing its first nonzero matrix entry changes the eigenvalues by a common scalar in the field. In searching for an eligible line, one need not enumerate character tuples. Starting with the span algebra, intersect each retained space with the eigenspaces for one further generator and each of the $\ell$ possible roots. Distinct surviving branches are independent. Hence their number never exceeds the dimension of the algebra. An operator on a simple factor transforming by a specified character is an intertwiner to a twist of that factor and spans a space of dimension at most one. The isotypic span acts by the same matrix on every copy. These facts justify the search and its bound including in the presence of multiplicities.

\subsection{Intrinsic trees and coordinates}
Within each isotypic tree choose at each transitive level the first parent in ambient echelon order, choose the split there as above, transport to all parents, and take least cyclic rotations. Ambiguity of transport consists of rotations. Continue to scalar leaves. Transport a fixed echelon basis from the first leaf and divide each transported tuple by the $\ell$-part of its first nonzero entry. The part is computed by a power one modulo $\ell^a$ and zero modulo $(|L|-1)/\ell^a$. Ambiguity of transport is a single scalar from $C$, so the normalized tuples are intrinsic. A block-preserving map commuting with $T$ fixes the initial summands and preserves all child spaces since the splitting operators lie in the span of stabilizers, and it commutes with the transports.

Take $W$ of all independent node rotations and leaf scalars in $C$, acting on these bases. Require full regular trees, compatible leaf dimensions and direct sums. The digits are parent-before-child rotations followed by low digits of leaf scalar exponents. After earlier rotations vanish, the next node is fixed, so its rotation is additive. With lower $j$ scalar digits zero, powering by $\ell^{a-j-1}$ gives the next digit by at most $\ell$ comparisons. A guessed tree and its digit chain permit all checks before intrinsic recomputation. For recomputation use parent orbits and Schreier generators, compressing in the guessed $W$ after each step. Reject an orbit exceeding $d$ spaces. True orbits never exceed their level sizes. There are at most $d$ leaves and fewer than $d$ internal nodes. Both the digit chain and the number of generator operations are polynomial. Recompute all the intrinsic choices, checking equality and rationality of the subgroup generators.

For clarity, transporting a split means carrying the entire cyclically ordered set of children to another parent. For a chosen local root of unity the ambiguity is a rotation, since the transporting elements differ by a parent stabilizer. A choice of starting child by the least echelon description makes the ordered list independent of the transporting word. At a leaf a stabilizer acts by a common scalar on its whole multiplicity space. For a transported basis tuple, divide \emph{all} vectors by the same primary part from the first nonzero entry of the tuple. Two transports differing by a primary scalar now yield identical tuples. The remaining ambiguity in the action on tuples is by primary scalars, as required for membership of $T$ in $W$.

If an isotypic space has simple dimension one there is a single leaf, even if the multiplicity is large. Distinct named blocks are kept separate. A statement that every commuting map preserves every leaf across blocks would fail even for the trivial group on two identical one-dimensional blocks. The only such preservation statement here concerns block-preserving maps.

The rotation and scalar tests give more than an abstract chain. A proposed matrix can be tested by acting on the ordered leaf bases, checking the implied child permutations against the allowed rotations and reading the common scalars on each tuple. The lift of a rotation maps the chosen bases of the leaves to the corresponding bases, using their remaining child indices. The lift of a scalar digit at a leaf multiplies the whole tuple by the designated power of a fixed primitive primary root. Thus one can write and evaluate the individual lifts. The number of scalar digits per leaf is bounded by $d\log_2 q$. At the defining prime one uses at most $e d^2$ positions.

\subsection{Selecting an orbit element}
To select $r\in gW$ in this case, normalize each image leaf tuple by its primary scalar and minimize subtree sequences from the bottom up under rotations. Independent minimization within the children followed by least rotation is exact for this group. In either characteristic, write $g=rw$. Right-clear the digits of $w$ at all subgroup pivots. The result is unique in $wT$ by the first-difference argument. Thus the final matrix lies in $gT$, hence is rational and obeys the original block constraints. This proves the right-orbit test even if some intermediate matrices are over $L$ only.

We spell out the last clearing operation. Use the pivots in increasing order. At pivot $i$ multiply the current element of $W$ on the right by a power of the corresponding subgroup generator, canceling the digit there. The digit rule prevents any change to earlier digits. Two resulting strings in one right orbit would first differ at a nonpivot position, and their quotient would have a leading position impossible for $T$. Thus $gT$ contains exactly one selected matrix. This proves Proposition~\ref{prop:codes}. Only the root choices for polynomially bounded $\ell$ require trials up to $\ell$. Neither the defining prime nor the cardinality of the ground field bounds the running time in unary.

\section{Unsigned records for individual primes}\label{sec:records}

Fix $\ell\in\mathcal P$. Write $a_\ell$ for the largest power of $\ell$ dividing an integer $a$. The Sylow theorem gives an index prime to $\ell$. To realize the \emph{square} of this index we shall use a second quotient, inside a normalizer. We need only a canonical description of the subgroups that occur at the largest order. Allowing some smaller orders to be absent is useful for primes that exceed the dimension.

\begin{prop}\label{prop:unsigned}
In the dense model there are prime records as required in Proposition~\ref{prop:conversion}, independently of the signed source hypothesis.
\end{prop}

\subsection{Two decorations}

Use the subgroup construction in Section~\ref{sec:primes} and the section lemma of Section~\ref{sec:flags}. For each $\ell$ and each represented subgroup $R\le H$ of order $\ell^j$ attach independent decorations counted by
\[
                     |X|/|R|,\qquad |N_H(R)|/|R|.
\]
The codes must contain each Sylow subgroup exactly once. At the characteristic and at primes at most the total dimension this follows from the canonical subgroup and multiplication orbit tests. For larger nondefining primes every $\ell$-subgroup is abelian. A nonlinear irreducible constituent of an $\ell$-group in this characteristic would already have dimension at least $\ell$, by the cyclic splitting argument of the subgroup codes. We give the large-prime construction separately.

For clarity, when Proposition~\ref{prop:codes} applies, the first decoration consists of a selected matrix $g$ in $X$, reduced for the right multiplication action of $R$. For the second, choose a selected matrix $u$ in $H$ and check $uRu^{-1}=R$ by testing the conjugated generators. Inclusion suffices by equality of orders. Both conditions are constant on right $R$-orbits. This proves the formulas in that case.

\subsection{A commutative algebra in place of generators}

Guess a commutative reduced unital algebra $A$ of vertexwise matrices by its echelon basis. Write $L=H\cap A^\times$ and let $R$ be its $\ell$-part. Recover $|L|$ by the ungraded section test. Require $|R|=\ell^j$ and $A=k[R]$. The latter test asks for a strict drop of the $\ell$-part of $|L|$ in each maximal proper unital subalgebra. In a product of fields any proper subalgebra restricts one projection to a proper subfield or identifies two isomorphic projections, because each surjection to a field uses one factor of the subalgebra. It suffices to test these polynomially many restrictions and identifications. Equality of orders at $\ell$ is equivalent to containing $R$ by abelianness of $L$. Conversely, for any Sylow subgroup of $H$, its span is commutative reduced by simultaneous diagonalization and cannot enlarge the primary part inside $H$. The span is uniquely forced.

For $X$ use one echelon code per subspace $gA$ meeting $X$ in an invertible matrix. From each primitive idempotent $e$ take the first basis vector $v_e$ of that subspace with $v_e e\ne0$ and form $r=\sum_e v_e e$. For a genuine translate $g^{-1}r$ is a unit of $A$ by inspection in every field factor. Check invertibility, equality of subspaces with $rA$ and feasibility in $rA^\times$ by the section test. If $g,g'\in X$ then they give the same subspace exactly when $g^{-1}g'\in L$. Therefore use $|L|/|R|$ tags for each subspace. For the other decoration replace $X$ by $H$ and require $rAr^{-1}=A$. Normalizing $R$ implies this equation by the span condition, and the reverse implication inside $H$ follows because $R$ is characteristic in $L$. The test is constant on the translate. Also $L\le N_H(R)$. This proves the two decoration formulas and the support condition.

For the algebra checks, test the identity, closure and commutativity on bases. In a commutative finite algebra over $k$, injectivity of the $q$-power map is equivalent to reducedness. A nilpotent would be killed by an iterate, and a kernel element is nilpotent. The field decomposition is verified as in Section~\ref{sec:arithmetic}. For a field of degree $d$ the maximal subfields over $k$ have degrees $d/r$ for primes $r\mid d$ and are obtained by a Frobenius fixed-space calculation. Two degree-$d$ factors admit $d$ identifications. Thus this check does not quantify over a family indexed by all elements of a large field.

\subsection{The highest prime row}

For a Sylow subgroup $R$ the conjugacy count cancels the unknown normalizer order. On a positive input the sum at the highest prime row is
\[
           [H:N_H(R)]\,\frac{h}{|R|}\,\frac{|N_H(R)|}{|R|}
                         =(h/|R|)^2 .
\]
This includes primes absent from $h$, where the trivial subgroup gives the two counts $h,h$.

Every accepted subgroup has order dividing $h$, and the first decoration certifies a comparison even in a lower row. These observations complete the proof of Proposition~\ref{prop:unsigned}. In particular Corollary~\ref{cor:scale} now applies unconditionally to the dense model.

\begin{ex}[A row with nonunique subgroups]
For $H=\GL_2(2)$ and the full comparison set one has $h=6$. At $\ell=2$ the three order-two subgroups are self-normalizing. Each contributes three first decorations and one second decoration. At $\ell=3$ the unique subgroup of order three contributes two of each. The totals are nine and four. This illustrates why selecting one guessed Sylow subgroup and ignoring its conjugates would not give the required row.
\end{ex}

\section{The intrinsic subgroups and the two flags}\label{sec:cores}

We now turn to the other input of the conversion theorem. In this part there is no target tensor and no comparison witness. The purpose of the construction is to establish the following proposition.

\begin{prop}\label{prop:source}
There are signed source records with a polynomial range of scores. Every record reports a divisor of $h$. The largest occupied score has signed mass one, and every record at that score reports $h$.
\end{prop}

A record will describe a normal prime subgroup, a product of nilpotent and perfect groups on graded spaces and a permutation image. This language describes the intended record. We do not have a test for normality in the unknown $H$. Instead each record will certify an order dividing $h$ by means of a normalizer \emph{inside} a graded image. Equality of orders will force the missing normality. The proof occupies Sections~\ref{sec:cores}--\ref{sec:optimal}.

\subsection{Two characteristic subgroups in a quotient}

We recall a few facts behind the generalized Fitting subgroup, supplying the short arguments to specify exactly which central kernels enter the count. See also \cite{Isaacs,GLS}. For a prime $r$, $O_r$ denotes the largest normal $r$-subgroup. A quasisimple group is perfect with nonabelian simple central quotient.

Put $P_*=O_p(H)$, $G=H/P_*$ and $F=F(G)$, the product of the normal prime cores. Since an extension of a $p$-group by a $p$-group is a $p$-group, $O_p(G)=1$ and $p\nmid |F|$. The group
\[
                          T=C_G(F)/Z(F)
\]
has trivial Fitting subgroup. Its Fitting subgroup would lift to a central extension of a nilpotent group, hence to a nilpotent normal subgroup of $G$ in $C_G(F)$. This lies in $F\cap C_G(F)=Z(F)$.

Thus $\operatorname{soc}(T)$ is a direct product of nonabelian simple groups $S_i$ and has trivial centralizer in $T$. Indeed minimal normal subgroups of a finite group are direct products of isomorphic simple groups, here nonabelian. Distinct minimal normal subgroups commute. A nontrivial normal centralizer would contain a minimal normal subgroup centralizing itself. Write $K_i^*$ for the derived subgroup of the preimage of $S_i$ in $C_G(F)$ and $K_*$ for their product. Each preimage is its derived group times $Z(F)$, by perfectness downstairs. Taking derived groups again proves the lift is perfect, with central quotient $S_i$. Distinct lifts commute since they commute modulo $Z(F)$ and the residual commutator would be a homomorphism from a perfect group to an abelian group. In particular
\[
 K_*\triangleleft G,\quad [K_*,F]=1,\quad
 K_*\cap F=Z(K_*),\quad C_G(F)\cap C_G(K_*)=Z(F).
\]
Every normal product $J$ of commuting quasisimple subgroups centralizing $F$ is a product of some of these components. Its image in $T$ has trivial center since that center is abelian normal. Thus the image is a direct product of simple groups. Every orbit product of these factors under $T$ is minimal normal in $T$, because normal subgroups of the direct product are products of factors. To see the last assertion, commute a normal subgroup with each factor on which it projects nontrivially. This places the image in the socle. The preimage of that image is $JZ(F)$, whose derived group is $J$ and also the product of the corresponding $K_i^*$. This argument handles centers shared by many components.

The factors in this description are intrinsic as an unordered set. In a product of nonabelian simple groups the factors are precisely the minimal nonidentity normal subgroups. The derived subgroup operation on their preimages then recovers the distinguished lifts. This will prevent a multiplicity coming from arbitrary decompositions of an abstract direct product.

\subsection{A coarse action and its refinement}

Guess a coded $p$-subgroup $P\le H$ and form the coarse flags by taking the full common fixed space successively on each vertex quotient. Each step on a nonzero space makes progress by orbit counting. Guess a further flag on every coarse grade, with no repeated terms. Let $B$ be the stabilizer of the refined flags, $\pi$ its graded homomorphism, $U$ its kernel and $G_0=\pi(H\cap B)$. Require $H\cap U=P$, using containment and the unitriangular order test. Thus all lifts of a specified $g\in G_0$ have exactly the same action on the coarse grades. Obtain that action using any lift provided by the section procedure with its fixed choices.

For example, if $g_1$ and $g_2$ are two lifts of a graded element, then $g_1^{-1}g_2$ belongs to $H\cap U=P$. That subgroup acts trivially on every coarse quotient by the very construction of the coarse flag. The coarse action is therefore a homomorphism on $G_0$. It makes sense to form an algebra from the action of a proposed graded component product before we know whether the flags are the intrinsic ones.

For the candidate component product $K$ below, form the algebra $R$ spanned by its lifted action on each coarse grade $W$. Require the refinement there to be the chain of distinct terms
\[
                  W,\quad JW,\quad J^2W,\quad\ldots,\quad 0
\]
in reverse order for $J=\operatorname{rad} R$. Guess a nilpotent two-sided ideal and check that its quotient $A_0$ is semisimple. These conditions characterize the radical, so there is just one correct subspace. Nilpotence is checked by successive multiplication up to stabilization. The semisimplicity check can use just linear equations over $k$ for a tensor $\sum x_i\otimes y_i$ in $A_0\otimes_k A_0$ with
\[
      \sum x_i y_i=1,\qquad
      \sum a x_i\otimes y_i=\sum x_i\otimes y_i a
                 \quad(a\text{ in a basis of }A_0).
\]
Indeed such a tensor turns any vector space projection $f$ onto a submodule into the module projection $v\mapsto\sum x_i f(y_i v)$. Conversely a semisimple algebra over a finite field splits into full matrix factors after scalar extension to the algebraic closure. This follows by the structure theorem for semisimple algebras, the finite division ring theorem and separability. In each factor take $\sum_i e_{i1}\otimes e_{1i}$ and sum over factors. Consistency descends by equality of linear ranks. Solve with free coordinates zero. This proof is valid even when the matrix size vanishes in $k$.

Each fine grade is semisimple for $K$ since $J$ annihilates it. The restriction of a simple $K$-module to a normal component is semisimple, since the sum of the simple submodules for that component is nonzero and $K$-invariant. These statements persist over the algebraic closure. At the true $P_*$ the coarse flag is $H$-invariant with unipotent kernel in $H$ exactly $P_*$ by normality. Thus $G$ has a faithful coarse action. With $K_*$ the refinement is also invariant under $H$ since conjugation preserves the action algebras and their radicals. Its unipotent kernel in $H$ again equals $P_*$. Later we force the groups abstractly before using uniqueness of the refinement.

\begin{rem}
The use of the radical is local to each coarse grade. Requiring the original representation to be completely reducible would exclude nonsplit extensions. Here a group preserving the coarse flag and normalizing the component product also preserves its radical filtration on every grade. This is the invariance needed for the equality case.
\end{rem}

\section{Nilpotent data and labels}\label{sec:fit}

\subsection{Candidates in the graded image}

Use the subgroup codes of Section~\ref{sec:primes}. For each nondefining prime $\ell\le n$ take a coded $Q_\ell\le G_0$ with an explicit trivial slot when needed. Require pairwise commutation and write $Y=\prod_\ell Q_\ell$. Take a commutative reduced unital graded block algebra $A$ centralizing $Y$, let $L=G_0\cap A^\times$, and let $D$ be the part of $L$ supported at primes greater than $n$. Test $A=k[D]$ by the section orders on maximal subalgebras as in Section~\ref{sec:records}, now comparing the large part. At the true flags one can take $Y,D$ to be those parts of $F$. Every large factor is abelian by the degree bound for prime groups. Hence its joint span is commutative reduced and invariant under $G$. Then $L$ is abelian normal in $G$, is contained in $F$ and contains $D$. Thus $YL=F$.

Take at most $s$ pairwise commuting quasisimple components in $G_0$, checking generators. Their product $K$ must centralize $Y,A$ and have $Z(K)\le YD$. For this last test split each center generator into prime parts by powering using the factorization of $N$. Require the defining part trivial, test the small parts in their $Q_\ell$ and the remaining parts in $A^\times$. The latter suffices since all generators belong to $G_0$. Centrality in $K$ is equivalent to centrality in each factor of a representing product. Consequently $K/Z(K)$ is a direct product of the simple quotients and $K\cap YD=Z(K)$. Apply the refinement check of Section~\ref{sec:cores}.

The number of factors is bounded because each contributes a simple group of order at least two to $K/Z(K)$, whose order divides $N$. All order computations here use the orders of the simple quotients. The possibly shared centers need no inclusion-exclusion. The central product $KYD$ has order
\[
                  |Y|\,|D|\,|K/Z(K)|.
\]
The source of the center generators and the computation of the simple orders will be given separately for two types of components.

\subsection{Characteristic subgroups of class at most two}

The following construction gives a permutation action of manageable degree even when $Q$ itself is too large to enumerate. Its purpose is to control the group of automorphisms that fix all labels. A faithful action on $Q$ would be a stronger requirement.

For a coded nondefining $\ell$-group $Q$ with $\ell\le n$ start with $C=Z(Q)$. While $C_Q(C)>Z(C)$ enlarge $C$ to
\[
 C\,\{x\in C_Q(C)\mid [x,Q]\le Z(C)\}.
\]
The added subgroup is the intersection of the centralizer with the inverse image of the center modulo $Z(C)$. All choices are characteristic. The old center belongs to the new center, and $[Q,C]\le Z(C)$ persists. The nontrivial normal subgroup $C_Q(C)/Z(C)$ meets the center of $Q/Z(C)$ nontrivially by orbit counting. Thus each enlargement is strict. After at most $\log_2|Q|$ enlargements one has $C_Q(C)=Z(C)$, $Z(Q)\le C$ and class at most two.

To implement the step, compute $\{x\in L\mid [x,T]\le N\}$ for subgroups $L,T\le Q$ and $N$ normal in $Q$. Descend from $D_0=Q$ by $D_{j+1}=ND_j^\ell[Q,D_j]$. In $Q/N$ this series advances at least one step in a central series with factors of order $\ell$. Compute the next term by normal closure of $N$, generator powers and pairwise commutators of the indicated generators, since these enforce centrality and exponent dividing $\ell$ in the quotient. Normal closure uses repeated adjunction of conjugates and digit compression. Each strict growth costs a factor of at least two in order. On the current subgroup satisfying $[x,T]\le D_j$ the commutator list against generators of $T$ modulo $D_{j+1}$ is a homomorphism by centrality. Greedy generation and sifting supply bases of the elementary factors. Express an element by removing the last independent generator at each step, trying at most $\ell$ powers. Take the kernel by including powers and commutators of the current group and products prescribed by a basis of the linear relation space on generator images. Modulo the powers and commutators ordinary vector addition proves generation. This gives all needed centers and relative centralizers.

\subsection{The permutation labels}

The span $R=k[C]$ is semisimple. Label the embeddings of $Z(R)$ over $k$ and, for each primitive central field idempotent $e'$, the lines
\[
                 e' Z(R)\,x,\qquad x\in C .
\]
These are subspaces over $k$ with the idempotent tag. On $e'R$ the elements $e'x$ are units and simultaneous eigenvectors for conjugation by $C$ over $e'Z(R)$, since $[C,C]\le Z(C)$. Equal characters force the ratio to centralize the span in this factor, hence give the same line. Distinct characters give independent vectors by subtracting a multiple of a conjugated shortest dependence. Thus there are at most $\dim_k R$ lines in total. Enumerate by multiplying the identity line in each factor by generators. Embeddings of any field factor use the common degree model with its restriction to $k$ fixed, followed by all $q$-Frobenius twists.

A normalizer fixing these labels fixes $Z(R)$ pointwise and sends each $x\in C$ to $x$ times an element of $Z(C)$. Indeed on each central factor the ratio is a scalar, and the ratio belongs to $C$. It fixes $Z(C)$ pointwise. The induced group on $C$ is an $\ell$-group by the injective homomorphism $\alpha\mapsto(x^{-1}\alpha(x))_{x\in C}$ into a product of copies of $Z(C)$. For an automorphism fixing $C$ pointwise and $x\in Q$, comparison of the conjugations of $C$ gives $x^{-1}\alpha(x)\in C_Q(C)=Z(C)$. The same injection with index set $Q$ proves that the induced group on all of $Q$ is an $\ell$-group. It fixes $Z(Q)$ pointwise.

Add the embeddings of $A$ as labels. For $F=YD$ with $Y$ the product of the small factors, a pointwise label stabilizer acts trivially on $D$ and through a subgroup of a direct product of $\ell$-groups on $Y$. Its induced group on $F$ is nilpotent and fixes $Z(F)$ pointwise. In particular, for any normal subgroup of this label kernel whose centralizer kernel on $F$ lies in $Z(F)$, central extension proves nilpotence, as needed in the order argument.

In the last assertion, if the normal subgroup under consideration is $I$, the kernel of the action of $I$ on $F$ is contained in $Z(F)$ and is centralized by $I$. A central series of its image lifts to a central series after inserting this kernel. Thus $I$ is nilpotent even when the images on several different prime groups occur simultaneously. This observation will be applied to a normal subgroup of the intrinsic quotient $G$.

\section{Recognizing the simple quotients}\label{sec:types}

Each component is stored by one of two methods. The first is canonical once a conjugation-invariant set is prescribed. The second has a large, exactly determined number of choices. We give priority to the first when it uses the full nonempty set of short classes. The threshold $b$ here and the field exponent below are local parameters independent of the base in the witness-count theorem.

\subsection{Short conjugacy classes}

Use a fixed polynomial threshold $b$ and put $X_b(S)=\{x\in S\setminus\{1\}:|x^S|\le b\}$. For any component $J$ with simple quotient $S$ and nonempty invariant $X\subseteq X_b(S)$, the set
\[
                 B_X=\{[\tilde x,\tilde y]:x,y\in X\}
\]
is independent of the lifts and generates $J$. Indeed $X$ generates $S$. The subgroup generated by the displayed commutators is normal by invariance, and the quotient by it is abelian since the chosen lifts together with the center generate. The verification has three stages.

\begin{enumerate}
\item Guess the sorted matrix set $B_X$ provisionally as $B'$, require that it permute itself under conjugation and verify that its permutation image $\Sigma$ is nonabelian simple by a permutation composition series \cite{Luks}. This is the central quotient since the set generates the proposed group.
\item Check the sorted list $X$ in $\Sigma$ for membership, nonidentity, nonemptiness, invariance and orbit bounds $b$. Sift its elements to obtain matrix lifts and recompute the entire set $B_X$. Require equality. In particular the generators really are commutators in their own group.
\item For center generators lift the permutation chain transversals by words. Keep the discrepancies obtained by sifting all original generators and, at each level, the Schreier generators for the next stabilizer from the level generators and transversals. Use the union of transversals there and below as level generators. Each discrepancy is central. Modulo these discrepancies the original generators are products of transversals, and Schreier rewriting successively moves any word in the kernel to deeper levels until trivial. This proves generation. Keep words as straight-line products with fixed rules, so there is neither exponential expansion nor a word count.

\end{enumerate}
For a fixed group and intrinsic $X$ this is one code. The permutation coordinates of $X$ are fixed once its intrinsic commutator set is fixed.

We bound the list length. In Lie type the class zeta bound at two in Liebeck and Shalev \cite[Theorem 1.10]{LS} gives $O(b^2)$ classes and $O(b^3)$ elements in the list. The large-rank assertion covers all sufficiently large ranks and the fixed-type assertion covers the finitely many smaller types, absorbing bounded exceptions. For $A_m$ the centralizer on a support of $j$ points has order at most $j^{j/2}$, by the cycle centralizer formula. A class of size at most $b$ has $j!/(2j^{j/2})\le b$, so $j=O(1+\log(b+1))$. There are at most twice as many classes on that support size as there are compositions of $j$, since cycle type determines a symmetric-group class and restriction can split a class in two. The sporadic cases have a constant bound. Thus impose a fixed polynomial cap on the list and its square on the commutator set.

Take $b$ large enough for all alternating, sporadic and cross-characteristic factors and all finite exceptions in the group models. Indeed some simple constituent for each actual component is nontrivial by perfectness. The projective representation of its simple quotient is faithful since a scalar image would be abelian. For alternating groups, conjugation on the endomorphism space gives a faithful representation of dimension at most $n^2$. The elementary abelian subgroup of disjoint double transpositions in odd characteristic or disjoint three-cycles in characteristic two gives $m\le4(n^2+1)$ by simultaneous diagonalization and faithfulness. Use a three-cycle class. For cross-characteristic Lie type with field parameter $q$ and absolute rank $r$ one has $q^r\le(n+1)^{O(1)}$ up to a constant by Landazuri and Seitz \cite{Landazuri}. Only polynomial growth is used. In bounded rank the order itself is $q^{O(1)}$. In growing rank the standard block special linear subgroup of degree proportional to $r$ also gives the bound directly. Use opposite isotropic spaces with the contragredient action on the partner, or a proper coordinate block in linear type. The row subgroup has all its nonidentity characters conjugate under the complementary special linear subgroup. In the faithful endomorphism representation they must all occur, giving $n^2\ge q^{\Omega(r)}-1$ up to a fixed rank cutoff. An elementary addition differs from identity by rank at most two in the ambient natural matrix. Its conjugates number at most $q^{O(r)}$ by factoring that difference through a two-dimensional space. Passing to the simple quotient only decreases this bound.

Here the threshold may be taken as a polynomial in $n+1$ with an absolute coefficient. One chooses it for the \emph{existence} of a short class, then applies the list bound to this fixed polynomial. One does not have to decide whether the computed list is maximal. At a fixed embedded group, equality of the list length with the intrinsic bound forces equality of the two sets. Moreover a successful test proves quasisimplicity. The generators are commutators, so the group is perfect, and the kernel of the conjugation action on its generating set is its center.

\subsection{Frames}

For the remaining case use the verification of Section~\ref{sec:Lie}. List models in characteristic $p$ in a fixed order by root type, twist, rank and field exponent, excluding the bounded exceptions. The order formulas bound rank and exponent by $O(s+1)$ for any eligible model. The classification of finite simple groups \cite{GLS} and the preceding estimates guarantee coverage. Allow overlap with short-class eligibility. A frame consists of generator images for a nontrivial homomorphism from a fixed simply connected finite model $L_0$ with simple central quotient $S$. Check it by the representation proof on the fine grades. Use the images of the model center for the center test. A proper kernel is central by perfectness and simplicity downstairs. All models have fixed field coordinates and pinning.

To avoid a dependence on the names of isomorphic components, a type priority is attached to the model, independent of the tuple of matrices. One can choose successive positive integers in reverse order in the polynomial list of models. Put zero on a short-class description for this priority, which will be used only after maximizing the short lists. For each model admitting a frame of a given embedded component, all its identifications with that component have the same priority.

\section{Certificates for finite groups of Lie type}\label{sec:Lie}

This section and the next give the details needed to use a presentation theorem inside a counting proof. Three issues are important. A coordinate of an element of a simple quotient must have one encoding. A frame must be evaluable on the cover, even when the finite simple group has several possible central extensions. Finally the proof that a tuple is a representation must itself be unique. For the moment $L$ denotes the simply connected finite model called $L_0$ above, and $F$ denotes a Steinberg endomorphism. We return to the graded notation in Section~\ref{sec:image}.

\subsection{The central extension}

Let $k$ have characteristic $p$, let $\mathbf G$ be simple simply connected over $\overline{\mathbb F}_p$ with a fixed split pinning, and write
\[
       L=\mathbf G^F,\quad C=Z(\mathbf G)(\overline{\mathbb F}_p),
       \quad Z=C^F,\quad S=L/Z .
\]
All algebraic groups in this proof are evaluated on geometric points. Use the standard Steinberg maps $F$. For an ordinary twist take $F=\gamma\,{\rm Fr}_{p^f}$, including $\gamma=1$. Set $d=|\gamma|$, $b=df$. For a special twist take $F=\tau{\rm Fr}_{p^a}$ with $\tau^2={\rm Fr}_p$ and set $d=2$, $b=2a+1$. In either case $F^d={\rm Fr}_{p^b}$. Put $E=\mathbb F_{p^b}$. Write
\[
       F x_\alpha(t)=x_{\rho\alpha}(\epsilon_\alpha t^{p^{\kappa_\alpha}}).
\]
In ordinary cases $\kappa_\alpha=f$. For the special twists $\kappa_\alpha=a+1$ on short source roots and $a$ on long source roots. This convention follows from \cite[Theorems 28--29 and their corollary]{Lectures} and \cite[Definition 3.1]{BMO}.

Use models with $L$ perfect and $S$ nonabelian simple. The finite small exceptions to simplicity or perfectness are covered by the short-class argument. See \cite[Theorems 5 and 34]{Lectures}. One can also assign all bounded multiplier exceptions to that argument without changing the threshold argument. The relevant version of the automorphism theorem is for the standard setup of universal or adjoint \textbf{type} in the terminology of \cite[Theorem 3.4 and Propositions 3.5, 3.8]{BMO}. In particular $C_{\mathbf G}(L)=C$, so $Z(L)=Z$.

Here is a direct justification of the lifting step. For an intrinsic component $D$ in the graded quotient $G$, $Z(D)$ lies in $F(G)$, which has order prime to $p$ since $O_p=1$. More explicitly, the central kernel above a socle factor lies in $Z(F(G))$, and a central element of $D$ maps to the trivial center of that factor. Given an isomorphism $\iota:S\to D/Z(D)$, pull back $D\to D/Z(D)$ along $L\to S\xrightarrow{\iota}D/Z(D)$. This is a central extension of $L$ by $Z(D)$. It splits by \cite[Proposition 3.8]{BMO}. Project the splitting to $D$. Its image $I$ satisfies $IZ(D)=D$ and hence $D=[D,D]\le I$. Any two lifts differ by a homomorphism $L\to Z(D)$ and are equal. Thus every quotient isomorphism gives exactly one frame. The same reasoning with $D=L$ lifts automorphisms of $S$ to automorphisms of $L$ and gives the composition law by uniqueness. This proof needs only the central extension statement for kernels of order prime to $p$. For the full multiplier theorem outside the exceptional list see \cite[Theorem 6.1.4 and Table 6.1.3]{GLS}.

The same proof applies to any accepted component with center of order prime to $p$. If there is a frame, the set of all frames with that model and image is consequently a free transitive $\Gamma=\Aut(S)$-set under precomposition. In particular it has cardinality $a=|\Gamma|$. It is essential here that the kernel in $Z$ can vary. An outer automorphism may move a specified subgroup of the center. Restricting a priori to one kernel could destroy transitivity on the quotient identifications.

\subsection{Polynomial group coordinates}

Use the adjoint representation on the split Chevalley Lie algebra with the basis of simple coroots and root vectors. Its dimension is $r+|\Phi|$ for rank $r$ and root system $\Phi$. It is faithful modulo $C$ on geometric points. Indeed the kernel is a proper closed normal subgroup, as the torus acts on each root line by the corresponding nontrivial character. Its identity component is trivial by simplicity, and a finite normal subgroup of a connected group is central. Conversely every central element acts trivially. This argument permits bad characteristic and a nonsimple Lie algebra. On $L$ this gives a faithful representation $R$ of $S$ over $E$.

The needed root data have uniform polynomial cost. With bounded rank, fix the finite integral Chevalley tables once. For growing classical rank use the elementary root matrices in the classical construction over characteristic zero, with opposite signs and scales chosen by the rank-one formulas. Their linear terms, together with the simple coroots, give the Chevalley basis. Brackets by matrix commutators and expansion in that basis determine the integral adjoint matrices. Compute the divided powers $(\operatorname{ad} e_\alpha)^j/j!$ integrally before reduction, as in \cite[Sections 1--3]{Lectures}. The root strings and the opposite pair bound $j$ by an absolute constant. The two-root commutator constants are obtained by collection in rank at most two. Equivalently compare the formal adjoint matrices of both sides in a positive system containing the two nonopposite roots, using the coordinate extraction below. Pinned symmetries on nonsimple root parameters can be read by transporting a simple root along a chosen Weyl word. Fixed reduced expressions are obtained by successive simple descents, of length at most $|\Phi^+|$. All these operations use polynomially many entries of polynomial bit length.

For a positive unipotent word in an ordered product of root subgroups the parameters can be recovered from its adjoint matrix by increasing ordinary height. In the column corresponding to $e_{-\alpha}$ the projection onto the toral subspace has linear term $t_\alpha [e_\alpha,e_{-\alpha}]$. This coroot is nonzero even modulo $p$, because a coroot is primitive in the simply connected cocharacter lattice by Weyl conjugacy to a simple coroot. Every other term there is a product whose root weights sum to $\alpha$ and hence uses strictly lower heights. This follows from torus conjugation as an identity of algebraic characters, unaffected by coincidences of differentials in small characteristic. Subtract the known contribution by evaluating the ordered product with all higher and current parameters zero. The negative unipotents use reversed signs. This also extracts coordinates for the commutator calculation without requiring faithful matrices of the spin cover.

\subsection{Generators of fixed points}

For generators of $L$, use the fixed positive and negative unipotent groups, which generate by \cite[Lemma 64]{Lectures} and ordinary root generation in the split case. For ordinary twists filter by height. For the special twists use the following finite procedure to respect the interchange of lengths. Draw arrows from each of two positive roots to every root occurring with nonzero coefficient in their commutator over the closure, allowing every ordering of the positive root groups. Only bounded ranks use this enumeration. Each arrow strictly raises ordinary height, and the set of arrows is invariant under $\rho$ since $F$ is bijective on geometric points and sends each ordered product to a permuted ordered product. Filter by longest incoming path length. In either filtration the subgroups from the current and later layers are normal in the unipotent group, with additive successive quotients central in the corresponding truncations, by commutator collection.

Compute a prime-field basis of the fixed vectors in each additive layer, then lift each basis vector through the later layers. At each step the correction satisfies an affine equation with linear part $F-1$ on that layer, since the layer is central. Compute the discrepancy in root coordinates by the preceding extraction. Each cycle over the closure reduces to $u\mapsto c u^{p^j}-u$ with $c\ne0$, $j>0$, hence is surjective. Every corrected fixed prefix has coordinates in $E$, since it is fixed also by $F^d$ in that quotient. Thus linear solving over $\mathbb F_p$ in $E$ suffices. Fixed choices of pivots and zero free variables give a unique list. These lifts generate by passage through the layers. The construction produces root words of polynomial length with every root parameter in $E$. For orders use \cite[Sections 9 and 11, Theorem 35]{Lectures} and the classical product formulas. No enumeration of an unbounded Weyl group occurs.

\subsection{Central lifts and Bruhat charts}

The geometric center is the kernel on the split torus of the simple roots. Put $m=|\det A|_{p'}$ for the Cartan matrix $A$. Smith form gives exactly $m$ points, all in the torus of $m$-torsion, with $m\le r+4$. Factor $X^m-1$ over a field of degree at most $m$ containing its roots and choose the first root of order $m$, tested on the prime divisors. In exponents solve the Cartan congruences modulo $m$. One may diagonalize prime power by prime power by using a nonzero pivot of least valuation and clearing its row and column, then combine by the Chinese remainder theorem. The number of solutions to list is $m$. Testing $F$ gives $Z$.

For an asserted element of $S$ guess a Bruhat chart for a lift in $L$, with all parameters in $E$,
\[
       u\,t\,n_w\,v,\qquad u\in\mathbf U^+,\quad t\in\mathbf T,\quad
       v\in \mathbf U^+\cap n_w^{-1}\mathbf U^-n_w .
\]
Use fixed ordered root coordinates, simple coroot coordinates and a fixed reduced word in the standard simple reflection representatives for $n_w$. Uniqueness is \cite[Theorem 4$^\prime$]{Lectures}. For ordinary twists check that $w$ is diagram-fixed, $u,v$ are fixed by comparing adjoint matrices of their words, and $t$ is fixed by the prescribed power and permutation on coroot coordinates. Indeed $F(n_w)=n_w$ for fixed $w$. In the split case all representatives are over the prime field. The nontrivial ordinary twists are simply laced, where independence under braid moves follows from commuting orthogonal representatives and the three-term relation for the standard $3$ by $3$ representatives in the rank-two $A_2$ subgroup. Any two reduced expressions are related by braid moves. Thus these checks are necessary and sufficient by uniqueness of the chart. For special twists $C=1$ on points, so compare the adjoint matrices of the whole word and its $F$-image. All fixed elements have parameters in $E$ by uniqueness applied to $F^d$.

Finally minimize the chart over the $|Z|$ choices obtained by multiplying the torus coordinate by the elements of $Z$. Check the claimed $R$-matrix by multiplication. This accepts exactly one lift chart per element of $S$. Products, inverses and images in $S$ may be certified by their unique charts and checked on faithful matrices. Verification of affirmative instances suffices here. No choice of a Bruhat decomposition or a central lift survives.

\subsection{Outer representatives and an induced representation}\label{sec:outer}

Write $\Gamma=\operatorname{Aut}(S)$. By \cite[Definition 3.3, Theorem 3.4 and Proposition 3.5]{BMO}, the automorphisms of $L$ are products of inner-diagonal automorphisms and field-graph automorphisms, with trivial intersection of these two parts. The same holds on $S$ by the lift argument. List powers of prime Frobenius with exponents $0,\ldots,b-1$. For split groups include the diagram symmetries and the length-exchanging maps for the three special pairs of type and characteristic. The square of a length-exchanging map is field Frobenius. For twisted groups use just the field powers. Test equality of these field-graph products by equality on the fixed generators in $R$. Retain the first of each, taking identity first. The trivial intersection ensures distinct retained products represent distinct cosets modulo inner-diagonal automorphisms.

The diagonal classes modulo inner automorphisms are indexed by
\[
                     C/\{z^{-1}F(z):z\in C\}.
\]
Indeed an algebraic conjugator $g$ normalizing $L$ satisfies $g^{-1}F(g)\in C$ by the geometric centralizer statement. For each $z\in C$, choose $t_z\in\mathbf T$ with $t_z^{-1}F(t_z)=z$ and take $t_1=1$. Then $gt_z^{-1}\in L$ for $z=g^{-1}F(g)$. Two such conjugators induce the same outer automorphism precisely when they differ by a product of an element of $L$ and a central element, again by the geometric centralizer. This gives the displayed quotient.

In the special cases $C=1$. In the ordinary cases, set $q=p^f$ and let $s$ be the degree of $\mathbb F_q(\mu_m)$ over $\mathbb F_q$, with $s=1$ when $m=1$. In each diagram cycle of length $j\mid d$, the equations reduce to $u^{q^j}=c u$ for $c\in\mu_m$, with other coordinates forced. Nonzero solutions exist over the closure and all lie in the extension of degree $dsm$ over $\mathbb F_q$. Indeed $s$ iterations give $u^{q^{js}}=c' u$ with $c'\in\mu_m$ fixed by $q^{js}$, and iterating this latter power $m$ times kills the multiplier. Take the first nonzero vector in an echelon basis of the solution space over $\mathbb F_q$. This treats triality as well. A diagonal automorphism acts on root parameters by multiplying by the relevant root value at $t_z$.

Combining the two lists gives one lift $\eta_i$ per outer class, with identity first and length at most $6bm$. Use coordinates $\eta_i\operatorname{Inn}(s)$ for $\Gamma$. These are unique. Products, inverses, and conversion of a specified action on generators to coordinates have unique affirmative certificates by checking agreement on the generators. In evaluating a product of actions one may use explicit words, or supply the unique $S$-chart at each intermediate step and check its matrix. This prevents growth of expanded words for a long product. To construct the faithful linear action of $\Gamma$, write
\[
                  \alpha\eta_i=\eta_j\operatorname{Inn}(s_i).
\]
On the summand indexed by $i$ use $R(s_i)$ with target summand $j$. The multiplication rule gives a representation. Any kernel element fixes the identity summand and is inner, and faithfulness of $R$ there forces the identity. The coordinates in each block computation have unique affirmative certificates. For a matrix claimed to belong to this group, guess its unique coordinates and verify the entire matrix. The formulas also give $|\Gamma|=|S|\,|\Gamma/S|$ and explicit arithmetic on the polynomial-size outer quotient. In particular one never depends on a verifier certifying a failed search for an inner conjugator.

\begin{ex}[The identity block]
Take $\alpha=\operatorname{Inn}(s)$ in the induced representation. On the identity block it acts by $R(s)$. On the block indexed by $\eta_i$ it acts by $R(\eta_i^{-1}(s))$. Thus even an automorphism that does not stabilize an individual representation can be included by permuting the blocks. The number of blocks is the outer order, with no factor of $|S|$ in the dimension.
\end{ex}

\section{Verifying a frame by its root polynomials}\label{sec:digits}

\begin{prop}\label{prop:frame}
For the models of Section~\ref{sec:Lie} the generator tuples of nontrivial semisimple representations over $k$ have a polynomial-time test with exactly one affirmative certificate. The verified data evaluate the representation on the chosen words for central elements, group elements and images of generators under lifted automorphisms.
\end{prop}

\subsection{The verifier}

Let $A_i$ be the proposed matrices on the fixed generators of $L$, acting on a based $k$-space $V$ of dimension $n$. Require invertibility and at least one nonidentity matrix. Work over the common field $B$ containing $k$ and $E$ of absolute degree $\operatorname{lcm}([k : \mathbb F_p],b)$ with the specified embeddings. Compute the unital matrix algebra $\mathcal A=B[A_i]$ by linear closure.

Require that $\mathcal A$ be semisimple, using the separability tensor of Section~\ref{sec:cores}. The test is over $B$. In this section $H$ denotes a height bound and $J$ the number of digits. Index the generators independently of the digit positions.

Let $J=\max_{\alpha\ {\rm simple}}\kappa_\alpha$. For each $0\le i<J$ and root $\alpha$ require a polynomial
\[
            X_{i,\alpha}(t)\in\mathcal A[t],\qquad
            \deg X_{i,\alpha}\le Hn ,
\]
where $H$ is the largest height of a positive coroot. This is polynomial in $r$, directly by listing the coroots. Store the coefficients as actual matrices in the original coordinates. Use the following tests.

\begin{enumerate}
\item In each digit check the simply connected Chevalley relations over the closure as polynomial or Laurent identities. Use additivity with $X(0)=1$, the Chevalley commutator relations for distinct nonopposite roots, and $h_\alpha(st)=h_\alpha(s)h_\alpha(t)$ with the usual words
\[
       w_\alpha(t)=X_\alpha(t)X_{-\alpha}(-t^{-1})X_\alpha(t),
       \qquad h_\alpha(t)=w_\alpha(t)w_\alpha(-1).
\]
In rank one include $w_\alpha(t)X_\alpha(u)w_\alpha(t)^{-1}=X_{-\alpha}(-t^{-2}u)$ in place of the two-root commutator relations. These are exactly the required presentations by \cite[Theorem 8, including relation (B$^\prime$)]{Lectures}. Check cross-digit commutation coefficientwise. There are at most two variables per identity, and every root substitution has bounded exponents. Replace inverses of root words by reversed words with negated parameters.
\item Evaluate the finite generator words replacing each $x_\alpha(t)$ by $\prod_{i=0}^{J-1}X_{i,\alpha}(t^{p^i})$ and require the proposed matrices. The large powers are applied to field elements only.
\item Compute the subspace $W$ fixed identically by all positive roots in every digit, by taking the common kernels of the coefficients of $X_{i,\alpha}-1$. For each simple $\alpha$ and digit $i$ require that all Laurent coefficients of $h_{i,\alpha}(t)$ outside the following set annihilate $W$,
\[
               \{0,\ldots,p-1\}\ \text{ if }i<\kappa_\alpha,\qquad
               \{0\}\ \text{ if }i\ge \kappa_\alpha .
\]
Inspect only the polynomially bounded support of the word. The test allows arbitrary multiplicities and different highest weights in $W$.

\end{enumerate}

\subsection{Why the certificate is forced}

\textbf{Soundness.} Over the closure the first test gives a representation of $\mathbf G^J$. It is rational since on the open cell it is regular in the unipotent parameters and invertible torus coordinates, and the homomorphism law gives regularity on all translates. The second test gives an action of $L$ via the successive Frobenius diagonal. Its matrices lie over $k$ because the finite generators do. Its span algebra over $B$ is $\mathcal A$, and the module is semisimple.

Moreover, over the closure the algebra spanned by the product-group action equals the scalar extension of $\mathcal A$. One inclusion uses coefficient membership, and the other uses the finite generator equations. Thus every absolute simple summand for the finite group is stable and simple for the product group. It is an outer tensor product of simple rational modules. For example restrict to one factor, whose socle is nonzero and stable under all other factors. Simplicity forces this restriction to be semisimple and isotypic, and the other factors act on its multiplicity space. Iterate. The common positive-unipotent fixed space on each such product is its highest line. The third test therefore imposes the $p$-restricted digit weights and exactly the forced zero digits. The sum of the digit weights with factors $p^i$ lies in the finite restriction range for $F$.

\textbf{Existence and uniqueness.} By Steinberg's tensor product and restriction theorems \cite[Theorems 41 and 43]{Lectures}, each absolute finite simple has a unique rational highest weight in the range
\[
                  0\le\langle\lambda,\alpha^\vee\rangle <p^{\kappa_\alpha}
                  \quad(\alpha\text{ simple}).
\]
See also \cite{SteinR}. Expanding each coordinate in base $p$ gives the required rational digit factors. The tensor product theorem identifies the finite simple with their Frobenius diagonal restriction. Extend identically over repeated copies. Any two such extensions on the specified matrices are isomorphic by an intertwiner of product-group modules, since the finite simples determine the digit factors. This intertwiner necessarily commutes with the original finite representation. For either extension every finite intertwiner commutes with the product group, since it acts only on the multiplicity spaces. Hence the two extensions coincide as actual matrices. This argument rules out hidden changes of basis, including on isotypic components.

On the constructed module each root value belongs to the finite span algebra over the closure, since on the distinct absolute simples this algebra is the product of full matrix algebras acting identically on repeated copies. The coefficients belong there by interpolation over the closure. The $|B|$-power Frobenius applied to the coefficient tables preserves the equations and the original generator tuple, including its root parameters. By uniqueness it fixes every coefficient. Intersecting the scalar-extended span with matrices over $B$ gives $\mathcal A$ by row reduction. Thus the entire certificate descends without a separate splitting-field test.

\textbf{Degree bound.} A digit highest weight has each simple coroot coordinate $c<p$. The first $c+1$ ordinary lowering powers on a highest vector are nonzero, since raising from step $s$ multiplies the previous vector by $s(c-s+1)\ne0$ for $1\le s\le c$. Their torus weights are distinct, so $c\le n-1$. Move any coroot or its negative by the Weyl group into the dominant chamber. Weyl invariance of the weights and domination by the highest weight imply $|\langle\mu,\alpha^\vee\rangle|\le H(n-1)$ for every weight $\mu$. A nonzero coefficient of $t^j$ in a root polynomial moves some weight $\mu$ to $\mu+j\alpha$ by torus conjugation. The change in coroot pairing is $2j$ as an integer, so $j\le H(n-1)$. This proves the bound uniformly, including small characteristics.

The same word evaluation computes the frame on the chosen lifts, the center and the images of the fixed generators under all lifted automorphisms. Words using algebraic torus conjugators can be evaluated over a compositum with the extension of Section~\ref{sec:outer}. The result on an element of $L$ descends to $k$. On the intrinsic fine grades the semisimplicity prerequisite holds because the radical annihilates each grade and each component is normal in their product. Indeed the socle for a normal component on a simple product-module is nonzero and invariant under the product. Consequently every frame of the same embedded component passes, independently of its central kernel.

This proves Proposition~\ref{prop:frame}. Note the different roles of the two fields in the argument. The rational highest weights and the torus weight comparison are taken over the algebraic closure. The unique certificate consists of matrices over $B$. Testing a Laurent identity on the points of the ground field would not justify the weight argument when that field is small.

\begin{ex}[One root and two digits]
On the natural two-dimensional module for $\SL_2(p^2)$ over its defining field, the upper positive root acts as $I+t e_{12}$. The first digit gives this polynomial and the second is trivial. On its field twist the finite formula is $I+t^p e_{12}$. The degree-one polynomial now belongs to the second digit and the first digit is trivial. The high power occurs only when evaluating on finite parameters. This distinction is why the degree bound in the certificate can be independent of $p$.
\end{ex}

\section{Normalizing the number of frames}\label{sec:weights}

\begin{prop}\label{prop:mass}
For each fixed embedded component admitting a frame with a given model, the frames admit decorations and signs with total signed mass one.
\end{prop}

The total is over all frames with that image and all decorations. Take one raw family of cardinality $a=|\Gamma|$ and, for each prime $\ell\mid a$, a family of known cardinality $d_\ell$ coprime to $\ell$. Their gcd is one. Choose integer coefficients for a linear combination equal to one by applying the extended Euclidean algorithm in increasing order of the primes. Each two-input step has coefficients bounded in absolute value by the larger input plus one. In the iterated combination the bit lengths therefore grow at most additively in the number of steps times the maximum input bit length plus a constant per step. Apply Lemma~\ref{lem:account}. Choose the first method whenever its cutoff applies, and otherwise choose the second method.

\subsection{Subgroups with canonical codes}

Include in the polynomial cutoff the dimensions and absolute field degrees of the faithful models, $n^2$, the degree of $k$, the outer and center orders, three times the defining field exponent, the bounded Weyl group orders and twice the classical natural dimensions plus four. At $\ell=p$ or at or below this cutoff choose a canonically coded Sylow $R$ of $\Gamma$ by membership and exact order. Include a selected representative of $gR$ with $g\in N_\Gamma(R)$, using Proposition~\ref{prop:codes} and testing conjugates of the generators of $R$ for membership. Check the representative itself in the induced model of $\Gamma$ by its affirmative coordinates. This yields $a/|R|$ decorations by Sylow conjugacy. Use trivial padding of representations for small nondefining primes larger than their dimension. For a given decoration normalize frames first under $P=R\cap S$. The quotient image in $\Gamma/S$ is polynomially small, so Schreier differences give generators of $P$ and the quotient order gives its order. Verify the canonical code of $P$ by containment of these generators and equality of orders.

For a frame $\theta$ let $A_\theta$ be the span algebra of its image in the actual graded matrices. Build a basis of words by a fixed scan of retained words times tuple generators, starting with one and retaining successive independent products. Let $B_\theta$ have these columns in the echelon basis of $A_\theta$. The action of $S$ by conjugation on this algebra is faithful, since an element centralizing all generators comes from the center. Denote it by $\sigma_\theta$. Under precomposition by $x\in P$, the word positions are unchanged and $B_\theta$ becomes $\sigma_\theta(x)B_\theta$. Require $B_\theta^{-1}$ to be normalized on the right under $\sigma_\theta(P)$, certified by generator containment and the known order. This gives one frame per $P$-orbit. Use the least normalized tuple among the polynomially many translates for $R/P$. Each normalizing correction can be certified by its unique preimage in $P$ since the action is free. This counts $a/|R|$ frames per decoration, so $d_\ell=(a/|R|)^2$.

The matrices for $P$ act on $A_\theta$ via the inner action of their lifts. Changing a lift by the center does not change that action. For the quotient comparison collect one representative of every element of the small image of $R$ in the outer group by a fixed breadth-first search on the generators. For each such representative, precompose and renormalize for the inner subgroup. A correction is checked by giving its coordinates in $S$, checking membership in $P$ and testing the resulting normal form. Freeness and the unique form prove uniqueness of that correction. The normalized tuples from different quotient elements are distinct since the frames form a free $\Gamma$-set.

\subsection{Toral Sylow subgroups at the remaining primes}

Let $\ell\ne p$ be prime above a cutoff exceeding $n^2$, $[k : \mathbb F_p]$, the dimension of the induced model, $b,d$, $|C|$, $|\Gamma/S|$, and every prime divisor of the Weyl group order. This is polynomial since classical Weyl groups embed in signed permutation groups on at most $r+1$ letters and the other types have bounded rank. Suppose $\ell\mid|\Gamma|$, so $\ell\mid|S|$. Set
\[
       c=\operatorname{ord}_\ell(p),\qquad M=\ell^{v_\ell(p^c-1)}.
\]

A Sylow $\ell$-subgroup $P$ of $L$ lies in an $F$-stable maximal torus. Start with $\mathbf H=\mathbf G$ and descend through $F$-stable connected reductive subgroups of full rank containing $P$. Their Weyl groups embed in that of $\mathbf G$ using a common maximal torus. If $P$ is central take an $F$-stable maximal torus in $\mathbf H$ by Lang--Steinberg. Here surjectivity follows directly from the orbits on $\mathbf H$ under $g\cdot y=gyF(g)^{-1}$. The stabilizer at $y$ consists of fixed points of $\operatorname{Inn}(y)F$. The $d$-th power of this endomorphism is an inner map times $\operatorname{Fr}_{p^b}$, with zero differential. Thus the stabilizer has dimension zero. Every orbit is full dimensional and locally closed, hence open in the irreducible group, so there is just one. Apply surjectivity to the transporter of a maximal torus to its $F$-image.

Otherwise choose $x\in P$ mapping to a nonidentity central element of $P/(P\cap Z(\mathbf H))$. For $y\in P$ write $yxy^{-1}=zx$ with $z\in P\cap Z(\mathbf H)$. Any maximal torus containing the semisimple element $x$ contains $z$, and $x,zx$ there are conjugate by a Weyl element, by conjugacy of maximal tori in the connected centralizer of $zx$. The Weyl element fixes $z$, so its order kills $z$, forcing $z=1$. Now $P\le C_{\mathbf H}(x)$. Every component of this centralizer has a representative normalizing the torus by the same conjugacy argument, and the torus lies in the identity component. The component group is thus a quotient of a subgroup of the Weyl group and has order prime to $\ell$. Consequently $P\le C_{\mathbf H}(x)^\circ$. The latter is connected reductive of full rank by the semisimple centralizer theorem, with roots the ones taking value one on $x$ \cite[Section 2.2]{Humphreys}. It is $F$-stable and has strictly smaller dimension. This proves torality.

\subsection{The common exponent}

Transport the stable torus to the pinned torus. Its map becomes $\phi=wF$ for a Weyl element $w$. Since $F$ induces an automorphism of the Weyl group, $\phi^d$ is a Weyl element times $p^b$ powering. Taking the order $j$ of that element gives $\phi^{dj}=[p^{bj}]$ with $\ell\nmid dbj$. Thus $c\mid bj$ and $v_\ell(p^{bj}-1)=v_\ell(p^c-1)$. On the split primary part $(\mu_M)^r$ the fixed subgroup is the image of the averaging idempotent
\[
          (dj)^{-1}\sum_{i=0}^{dj-1}\phi^i
                \quad\text{over }\mathbb Z/M .
\]
It is free since bases of the complementary images modulo $\ell$ lift together to an invertible matrix. The fixed subgroup of the primary part is exactly $P$ by the Sylow property. Projection to $S$ preserves its order since $\ell\nmid|Z|$. Thus the Sylow type is $(C_M)^u$ with $M^u=|S|_\ell$. The large field and $j$ are used only for existence.

To see the valuation step, since $\ell\mid |S|$ and $P$ is nontrivial, an element of order $\ell$ is fixed by the indicated power map. Hence $c\mid bj$. For $e=bj/c$ the factor
\[
              1+p^c+\cdots+p^{(e-1)c}
\]
is congruent to $e$ modulo $\ell$, a unit. The fixed primary group is therefore contained in the indicated $M$-torsion. Conversely a fixed point there belongs to the finite torus. The idempotent proof gives equal exponents in all the cyclic factors. This is important when we pass from order-$\ell$ eigenspaces to normalization for the entire Sylow subgroup.

\subsection{A basis for the elementary subgroup}

For the elementary subgroup construction take absolute degree $\operatorname{lcm}([k : \mathbb F_p],b,c)$. Indeed $c\le b\dim R$ by the order of the general linear group containing $S$, so bounded trials find $c$. This degree is prime to $\ell$ and the primary unit order of the field is exactly $M$. Write $Q$ for its size. A chosen $\zeta$ of order $\ell$ contributes exactly $\ell-1$ choices.

Every elementary subgroup $E_0$ of rank $u$ lies in a Sylow subgroup $P$ and equals $P[\ell]$. Hence the possible $E_0$ form one conjugacy class. Its simultaneous eigenspaces in $R$, ordered by actual echelon subspaces, give characters spanning the dual by faithfulness. Use the first $u$ independent characters and prescribe their values on the proposed ordered basis to be $\zeta^{\delta_{ij}}$. This leaves one basis per $E_0$ for the chosen $\zeta$. The verifier first checks commutation and order $\ell$ of the proposed generators. The identity matrix of the selected character values in exponent coordinates proves independence. Exponents of eigenvalues relative to $\zeta$ are supplied and checked by equality of powers. They are unique in the interval $[0,\ell)$. Use the same ordering rule for the action on the frame algebra by conjugation. This action factors through $S$ faithfully since a lift acting trivially centralizes the entire image.

The eigenspaces are computed by successive splitting into common eigenspaces. In each split the characteristic polynomial and a sorted full factorization into distinct linear factors with their multiplicities suffice, followed by linear kernel computations. Since the subgroup is elementary abelian and the characteristic is different, the splitting is complete. The sum of the dimensions is checked. Ordering these \emph{subspaces} by their echelon bases is independent of the guessed generators. Greedy linear independence of characters is unchanged by any change of basis in the character space. Thus the dual prescription selects exactly one generating tuple.

\subsection{Two determinants}

In either space, each selected eigenspace is $P$-stable. Its determinant character restricts to its $E_0$-character raised to the dimension of the space, a unit exponent modulo $\ell$. Thus the selected determinant characters give an isomorphism $P\to(\mu_M)^u$, by injectivity on $P[\ell]$ and equality of orders. For $v\in N_S(E_0)$ use the determinants of $v$ from the selected spaces to their images in echelon bases. Under $v\mapsto vt$ for $t\in P$, the images remain unchanged and these determinants acquire exactly the indicated characters. For the frame use the first independent projections of the ordered word basis of its algebra onto each selected space. Under inner precomposition by $t$ the word basis transforms by conjugation, which commutes with $E_0$. The spaces, projections and selected positions remain unchanged, and the determinants acquire the corresponding characters again. In both free actions requiring $z^{(Q-1)/M}=1$ on each determinant leaves exactly one point per orbit. A containing $P$ is used solely in the proof and need not be unique.

The decoration includes the normalized element $v$, with its unique $S$-chart. To check $v\in N_S(E_0)$ give, for each conjugated basis element, its coordinates in the verified basis of $E_0$ and check the product equality. Uniqueness follows by independence. In the first determinant test use the matrix of $v:W\longrightarrow vW$ relative to the two echelon bases. In the second, project along the other simultaneous eigenspaces and express the retained columns of $B_\theta$ in the echelon basis of the corresponding space. The subspace $A_\theta$ itself is unchanged under precomposition. Each determinant is nonzero. The power $(Q-1)/M$ is prime to $\ell$, so raising to it is a bijection on $\mu_M$ and kills the prime-to-$\ell$ subgroup of the field units.

Hence the decorating family has cardinality
\[
        (\ell-1)[S:N_S(E_0)]
          \frac{|N_S(E_0)|}{M^u}\frac{|\Gamma|}{M^u}
        =(\ell-1)\frac{|S|}{M^u}\frac{|\Gamma|}{M^u},
\]
prime to $\ell$. There is no additional factor for ordering, torus transport, roots of order $M$, or choices of a containing Sylow subgroup. At the smaller primes the same affirmative coordinates suffice to certify the generators in the induced matrix model, inner corrections and quotient actions in the small-prime frame procedure.

This completes the proof of Proposition~\ref{prop:mass}. Its arithmetic is local to the model. A component can have many copies of an irreducible module and a large matrix centralizer. Neither order enters the multiplicity.

\begin{rem}[Why a containing Sylow subgroup is absent]
For a fixed elementary subgroup $E_0$, choose any containing Sylow subgroup in the proof. It centralizes $E_0$ and hence belongs to its normalizer. Its right action partitions the tested elements of that normalizer, and its inner action partitions the frames. The predicate on determinants refers only to $E_0$, the chosen $\zeta$, the element and the frame. The partition proves its cardinality for every such Sylow subgroup. Recording the partition would generally change the cardinality.
\end{rem}

\section{The action on labels}\label{sec:image}

Return to the graded action with $L=G_0\cap A^\times$. All the component records have now been specified. An important distinction will be that the abstract \emph{labels} are intrinsic to the candidate, whereas their numbering can depend on the frame. We keep the numbering fixed throughout the verification of a single candidate.

Let $\mathcal N\le G_0$ normalize $Y,A$ and carry the collection of actual components to itself, preserving kinds, short-class lists and model names. It need not preserve frames or decorations. Use a disjoint union of labels as follows.

\begin{itemize}
\item Take the Fitting labels of Section~\ref{sec:fit} of the small groups, and the embeddings of $A$.
\item Tag each short-class component by its commutator set with the individual matrices as labels.
\item On a framed component $J$ use $\operatorname{Iso}(S,J/Z(J))/\operatorname{Inn}(S)$ numbered using its frame, a set of outer group size.

\end{itemize}
Denote the action by $\rho$ and put $\Lambda=\rho(KY)$, computed from generators. Then $KYL\le\mathcal N$ and $L$ fixes all labels. These are group actions since conjugation transports the actual subgroups and the central quotient isomorphisms are carried by postcomposition. In particular, independently guessed numberings for isomorphic components do not require new choices when transporting them. The action of the small nilpotent groups and of short-class components can be nontrivial.

At the true flags, $YD=F$, $K=K_*$, with all nonempty short lists taken in full and preferred models elsewhere, $\mathcal N=G$. Moreover
\[
                           \rho^{-1}(\Lambda)=K_* F .
\]
First correct the label permutation by an element of $K_*Y$. A pointwise fixer centralizes each short-class component since it fixes every generator. It acts by an inner automorphism on each framed central quotient, hence on the component itself by perfectness. Remove these inner actions by elements of the framed components, which fix every label. The residual group $\ker\rho\cap C_G(K_*)$ is normal. By the Fitting labels its action on $F$ has nilpotent image fixing $Z(F)$ pointwise. Its kernel there lies in $C_G(K_*)\cap C_G(F)=Z(F)$. Thus the residual group is a central extension of a nilpotent group and lies in $F$. The reverse inclusion follows from $YL=F$.

When labeling an algebra by embeddings, use the same identification of $k$ on every component. To compose an embedding with a proposed algebra isomorphism, identify the matching numbered embedding by its basis values in compatible fields. These are pairwise computations of polynomial degree. With left actions the new label is obtained by precomposition with the inverse of the transport. On a framed component the frame identifies the quotient isomorphisms modulo inner maps with the outer group. The induced permutation is computed by multiplying in this small group.

\subsection{Source generator check}

Guess a canonical permutation group $\Pi\ge\Lambda$ on the labels. For each of its canonical generators $\tau$ we need a record proving $\tau\in\rho(\mathcal N)$. We give a construction in which records for that generator have total signed mass one \textbf{at the true data}. At every lower score only soundness of membership is needed.

As in the prime decoration proof, guess a subspace $gA$ and extract a representative $r$, now with the graded section test for $G_0\cap rA^\times$. Require that $r$ normalize $Y,A$ and transport the components with the required data. This checks membership of every feasible representative in $\mathcal N$ because $A^\times$ centralizes $Y,A,K$. Conjugate generators of each $Q_\ell$ and sift. Match short-class components by the actual sets of conjugated matrices and the induced quotient permutations, carrying the list too. For a framed pair with frames $\theta,\eta$ require the identity
\[
                   r\theta(x)r^{-1}=\eta(\widehat\alpha(x))
\]
on the fixed generating tuple, with $\widehat\alpha$ the lift of an automorphism of the common model's simple quotient. Transport always gives such an automorphism by the uniqueness of central lifts. Its quotient action is unique. The component matching itself is unique since distinct commuting nonabelian components cannot coincide. Compute the permutation $\beta$ in the fixed numbering and require $\beta^{-1}\tau\in\Lambda$. This proves the desired membership without supplying any correcting word.

Impose the following two checks to remove the \textbf{inner} actions of $K$. Require the tuple of conjugated short-class generators to be least in its orbit under the source permutation image on the commutator set. The entries are distinct, so the stabilizer chain gives a unique minimizing permutation. For each frame take only the fixed representative of the indicated outer class for $\alpha$ above. All these requirements can be met simultaneously starting from a feasible representative by right multiplication by the components. In a frame this uses precomposition by the inner difference between the two automorphisms. Different choices of central lifts give identical conjugations. Corrections for separate components commute. They preserve the condition on $\beta\Lambda$.

At the true data the feasible group elements giving the required permutation coset are exactly one multiplication orbit under $\rho^{-1}(\Lambda)=KYL$. Their normalized conjugations on $K$ are now identical. Two group elements attaining those conjugations in this orbit differ on the right by $Z(K)YL=YL$, since $Z(K)\le YD$. Every such difference preserves the tests. Thus the remaining subspaces form exactly one orbit under $Y$ with stabilizer $Y\cap L$. There is no ambiguity from elements of $G_0$ hidden in a subspace. Two feasible representatives there differ by $L$.

\subsection{Removing one prime at a time}

On the graded direct sum $V$ take the \textbf{full} commutant $E=\operatorname{End}_A(V)$, including maps across isomorphic blocks. Since $r$ normalizes $A$, conjugation by $r$ restricts to an invertible linear map $R_r$ on $E$. The assignment $rA\mapsto R_r$ is well defined and injective. Indeed the commutant of $E$ in $\operatorname{End}_k(V)$ is $A$ by the decomposition over the field factors and the matrix-unit identity. Further $R_{ry}=R_r R_y$ for $y\in Y$.

At the true data $L\le F=YD$, so $Y\cap L$ is exactly the part of $L$ at the small primes. Use the proposed integers
\[
        m_\ell=|Q_\ell|/|L|_\ell,\qquad m=\prod_\ell m_\ell
\]
over the small nondefining primes. Reject nonintegral ratios. At the true data $m$ is exactly the number of surviving subspaces and $m_\ell$ the order of the image of $Q_\ell$ on $E$ under conjugation. On lower candidates these formulas need not be correct. They are never used for the order divisor.

Allow one raw family consisting of these subspaces. For each prime with $m_\ell>1$ allow another family, requiring the canonical right representative $R_r$ modulo the image of $Q_\ell$. Guess a canonical $\ell$-group code of order $m_\ell$ containing the images of its generators. At the true data this forces the image exactly. Use the single-prime procedure of Section~\ref{sec:primes}, padding by a trivial summand up to dimension $\ell$ if needed. The output of taking a canonical representative in the general linear group lies in that same multiplication orbit. Every member of the orbit comes from an allowed subspace by equivariance. Thus the accepted subspace count for this family is exactly $m/m_\ell$. The gcd of $m$ and these quotients is one since every $m_\ell$ is the full $\ell$-part of $m$. For $m=1$ just use the raw family. Give each record its fixed signed Bézout coefficient. This gives total signed mass one for each required generator.

On an arbitrary lower candidate an incorrect image size or an extra subgroup image could change the number of surviving records. It cannot create a generator outside $\rho(\mathcal N)$, since the section, transport and permutation checks hold on the proposed subspace itself. There is no use of a false lower-row multiplicity in any equality argument.

\section{The optimal score}\label{sec:optimal}

Report
\[
                 M=|P|\,|Y|\,|D|\,|K/Z(K)|\,[\Pi:\Lambda].
\]
At every accepted record $\Lambda\le\Pi\le\rho(\mathcal N)$ by Section~\ref{sec:image}. The index divides $[\rho(\mathcal N):\Lambda]$. The product $|Y|\,|D|\,|K/Z(K)|$ equals $|KYD|$, a divisor of $|\rho^{-1}(\Lambda)|$. Hence $M$ divides $|P|\,|\mathcal N|$, which divides $|P|\,|G_0|=|H\cap B|$. In particular it divides $|H|$. At the true data the full action $\Pi=\rho(G)$ attains equality by the kernel identity. Every canonical generator has records of signed mass one by Section~\ref{sec:image}, for every fixed permitted frame choice.

Use the six successive priorities

\[
\begin{aligned}
 &\lfloor\log_2 M\rfloor,\quad\log_p|P|,\quad\lfloor\log_2|YD|\rfloor,\\
 &\lfloor\log_2|K/Z(K)|\rfloor,\quad\sum |X|,\quad \sum w .
\end{aligned}
\]
Here the list length is zero on a frame. The model preference $w$ is zero on a list and is a distinct positive integer for each model name, greatest for the first. These are bounded polynomial ranges. Fixed-depth mixed radix gives one polynomial range, unlike a separate digit per component.

\begin{enumerate}
\item A proper divisor is at most half, so the first priority forces $M=|H|$. Therefore $H\le B$, $\mathcal N=G_0$, $\Pi=\rho(\mathcal N)$ and $\rho^{-1}(\Lambda)=KYD$.
\item Now $P=H\cap U$ is normal in $H$. The next priority forces $P=P_*$. The projection from $H$ already identifies the abstract $G$ with $G_0$ even if a refinement has yet to be forced.
\item In that identification $YD$ is nilpotent normal, so the third priority forces $YD=F$. The next forces $K=K_*$ by Section~\ref{sec:cores}. Each proper inclusion loses at least a factor two in the respective order. The components themselves are the derived groups above the intrinsic simple factors. The action on each coarse grade is now fixed. Section~\ref{sec:cores} forces the refinement and hence every embedded group, and the span test forces $A$.
\item Each list length is bounded by the size of that component's full intrinsic list. Each full nonempty list can be used simultaneously, so the maximum sum forces them all. For the remaining components the sum of preferences forces the best eligible model on each, since they can be attained simultaneously. Model eligibility is invariant under ambient conjugation. No explicit test for absence of a better name is needed.

\end{enumerate}
At this row each fixed set of frame choices supplies one label numbering. The full permutation image has one canonical encoding in that numbering. Its generator checks have total signed weight one each, even if the generator list changes with the numbering. Sort the component records by kind, model and the actual matrix tuples. Different commuting nonabelian components cannot have the same tuple. Thus one independent choice for each embedded subgroup gives exactly one sorted list even for many isomorphic components. There is no factorial multiplier. Summing the product of the signed frame weights now gives one by Proposition~\ref{prop:mass}. Empty lists of components or generators contribute one. All these products have polynomial bit length. This proves Proposition~\ref{prop:source}.

\subsection{The order of verification}

We describe an order for checking the source data. This also verifies that the guesses of flags, component groups and images do not create a recursive dependence between tests.

\begin{enumerate}
\item Verify the ambient order, the canonical $p$-group and the induced coarse flags. Read the proposed refinements as actual subspaces on the coarse grades, in echelon coordinates. Their pullbacks fix all graded bases by the convention of Section~\ref{sec:conventions}. At this point the maps $\pi$ and the kernel $U$ are specified. Compute $|H\cap U|$ by the displacement test. Test each generator of $P$ for membership in $H\cap U$. This proves equality with $P$ before the coarse action of any graded element is needed.
\item Every subsequent membership query in $G_0$ on a specific matrix now uses the lift test with a prescribed parameter. This does not require a generating set of $G_0$. Test the small prime groups, $A$ and its restrictions and identifications. The computations with $L$ use only its order and primary parts, together with tests of particular matrices. In particular there is no need to write generators for a large subgroup of field units.
\item For a proposed component check its generators in $G_0$ and verify the short list or the frame using only the fine graded matrices. For the latter, semisimplicity is verified inside the test, without assuming the refinement is correct. Check commutation and the center conditions. Lift the now verified generators to compute their coarse action, and only then use the radical test to verify the refinement. This order permits simultaneous guesses of all subspaces while making each verification an ordinary forward calculation.
\item Form the labels and $\Lambda$. Read the code for $\Pi$ and its generator records. The verification of a generator uses the actual tuple of each component. It never uses the integer coefficient of a decoration. Frame decorations can therefore be checked last. Form the product of all signs, including the coefficient tags. Reject any unconsumed or incorrectly padded data.
\end{enumerate}

A potential ambiguity in this order concerns the self-action of $K$ at the third stage. The verified graded generators already define the subgroup $K$ of $G_0$. Their action on a coarse grade is determined by the homomorphism established in Section~\ref{sec:cores}. Even if two words in those generators have different chosen lifts, equality on the fine grades implies equality on the coarse grades. Thus the algebra used in the refinement test depends only on the embedded subgroup.

\subsection{Polynomial bounds for the joint record}

Let $l$ be the input length. A single polynomial in $l$ bounds the number of slots, the total number of entries, $n$, $\log q$ and $s$. Count all matrices on direct sums by their entries, using at most $n^2$ per original matrix. A filtration of a vertex of dimension $n_i$ has at most $n_i$ nonzero grades, and the total dimension stays $n$. A subspace of the full matrix algebra uses at most $n^4$ field entries for an echelon basis. The separability test uses at most $n^4$ scalar unknowns. The ordering on a family of subspaces compares their displayed bases including the dimensions.

Here are bounds for the objects whose sizes are less immediate.
\begin{itemize}
\item There are at most $s$ components. For one short component with list cap $c$, the generating set has at most $c^2$ entries and the conjugation action has degree at most $c^2$. The chain transversals on that action use at most $c^4$ permutations. The cap $c$ is polynomial by the class estimates, and the comparison of two such lists is a comparison of polynomial-size objects.
\item For one model of rank $r$ the root system has $O((r+1)^2)$ roots. Each digit table has one matrix polynomial of degree at most $Hn$ per root in the notation of Section~\ref{sec:digits}. The number of digits is at most the absolute degree of the model field. The model list has polynomial length because the order bound restricts both parameters and there are boundedly many families at each rank. The induced representation has dimension at most $6bm(r+|\Phi|)$ in the notation of Section~\ref{sec:outer}.
\item The nilpotent labels for each small prime use at most $2n^2$ positions, counting both the embeddings and the lines. Embeddings of the algebra of the large part use at most $n^2$ more. The component labels just bounded give a total degree $d$ polynomial in $l$. The canonical generator list for the image then has at most $d^2$ permutations. For each generator, the conjugation test on the commutant uses matrices of dimension at most $n^2$ before the prescribed padding.
\end{itemize}
All counts of auxiliary records used as coefficients are products or quotients of known group orders, dimensions or field orders with polynomial bit lengths. A choice among prime families adds a tag and the data of just that family. A product over components or generators concatenates a polynomial number of such records. There is a fixed number of nested products here. In particular one does not concatenate a fresh copy of the whole source verifier inside a generator test. The final signed selection over score rows has polynomial length by the fixed number of priorities. This completes the uniformity check for the conversion.

\begin{ex}[A label calculation with two small primes]
Suppose that after normalizing the inner actions for one image generator there are $72$ subspaces in the $Y$-orbit, with respective primary image orders $8$ and $9$. The two single-prime tests leave $9$ and $8$ subspaces. Give them coefficients $1$ and $-1$ and the raw family coefficient zero. Their signed total is one. The two selected sets need not be disjoint as sets of subspaces, since records include the choice of prime. They need not select a common subspace either. A requirement to pass both tests at once would have no such counting justification.
\end{ex}

\begin{proof}[Proof of Theorems~\ref{thm:tensors} and \ref{thm:order}]
For $N>1$ use Propositions~\ref{prop:unsigned} and \ref{prop:source} in Proposition~\ref{prop:conversion}. On every source record the statistic requested in Theorem~\ref{thm:order} can be evaluated after the unique factorization check on the reported order. Use $\mathcal S$ for the unrestricted statistic and $\mathcal T$ for the statistic restricted to positive comparisons. If $N=1$, use the identity comparison and the constant order one, with $T=m=0$ in the counting formula. All these cases allow a deterministic initial branch.
\end{proof}

\section{Consequences for other actions}\label{sec:applications}

There is a distinction between reducing an isomorphism decision and preserving the order of the source stabilizer. A reduction can introduce a large kernel on auxiliary variables. We give several examples where the kernel can be identified exactly. They also specify how much freedom is available in specifying the maps that constitute an isomorphism.

\subsection{Products, arrows and marked subspaces}

Consider a finite diagram of based vector spaces over the same field $k$. It can include linear maps, bilinear products with varying source and target, marked vectors, marked covectors, and ordered families of subspaces at its vertices. A comparison is a family of invertible maps $g_i$ at the vertices satisfying the evident intertwining equations and carrying all the marked data to their targets. For example a product $m:U\times V\longrightarrow W$ gives the condition
\[
           g_W m(u,v)=m'(g_U u,g_V v)
                         \qquad(u\in U,\ v\in V).
\]
When vertices coincide their maps must agree. For subspaces, only their images as sets are specified.

\begin{cor}\label{cor:diagrams}
The comparison problem for such diagrams is in $\EP$ with the precise count of Theorem~\ref{thm:tensors} for the order of the diagram automorphism group. The statistics of Theorem~\ref{thm:order} refer to this same group. Simultaneous determinant constraints can involve the vertex maps and the restrictions to marked subspaces with specified bases.
\end{cor}
\begin{proof}
Linear maps are tensors of type $W\otimes U^\vee$. Products are tensors of type $W\otimes U^\vee\otimes V^\vee$ by taking their structure constants. A vector or covector takes just one slot, with the appropriate variance. The tensor equations give exactly the required intertwining equations.

For a marked $a$-dimensional space $D\le V$, choose a basis by row reduction or use the specified basis. Introduce a fresh vertex $U_D=k^a$ and the injective basis matrix $i_D:U_D\longrightarrow V$. Use $i_{D'}$ on the target. For an existing comparison on $V$ the equation
\[
                        g_V i_D=i_{D'}u_D
\]
has at most one solution in $u_D$, by injectivity. It has one in $\GL_a(k)$ precisely when $g_V D=D'$. This uniqueness also holds for the homogeneous comparison. The projection forgetting all $u_D$ is therefore bijective on comparison sets and an isomorphism on the source groups. Determinant conditions on the restrictions become determinant conditions on the $u_D$. Different occurrences have independent fresh vertices even if their source subspaces coincide. Every matrix introduced has polynomial size. The two theorems apply.
\end{proof}

For instance an algebra with a prescribed identity, a linear functional and a chain of distinguished ideals can be presented with a product, a vector, a covector and marked subspaces. The proof does not require associativity or any condition on the characteristic. For a Lie algebra one uses the full bracket table. There is no passage between symmetric tensors and homogeneous polynomials by division by factorials. Such a passage could lose information when a factorial vanishes.

\subsection{Matrix spaces with independent or linked bases}

Let $\mathcal A,\mathcal B\le\operatorname{Hom}(U,V)$ be spaces of dimension $t$, specified by arbitrary spanning lists. The acting group $\GL(V)\times\GL(U)$ sends $\mathcal A$ to $g_V\mathcal A g_U^{-1}$. The set of pairs effecting the equality with $\mathcal B$ can be very different from the set carrying one ordered spanning list to another. Use reduced bases $A_i,B_i$, discarding all dependencies first. Write $D=k^t$ and form the evaluation maps
\[
 \begin{aligned}
 e_{\mathcal A}:D\times U&\longrightarrow V,
 & e_{\mathcal A}(z,u)&=\sum_{i=1}^t z_i A_i u,\\
 e_{\mathcal B}:D\times U&\longrightarrow V,
 & e_{\mathcal B}(z,u)&=\sum_{i=1}^t z_i B_i u.
 \end{aligned}
\]
The comparison condition on these maps is the identity
\[
             g_V A_i g_U^{-1}=\sum_j w_{ji} B_j
                       \qquad(1\le i\le t)
\]
with $w\in\GL(D)$. When the two spaces match under the given pair, the matrix $w$ is unique. This proves the conclusion of Corollary~\ref{cor:diagrams} for equivalence of matrix spaces. It also proves it for simultaneous comparison of several spaces with some or all of their vertex changes linked, and for conjugacy of spaces of endomorphisms by taking $U=V$ as one vertex.

For spaces of bilinear forms on $U$, replace $V$ by the dual occurrence of $U$. The action becomes inverse congruence and gives the usual equivalence question since the acting change of basis can be inverted. A further possible condition is
\[
                    \det(w)\det(g_U)^m=1
\]
for a supplied integer $m$. This equation makes sense for the homogeneous group without choosing a volume form on the space of bilinear forms. In a comparison between distinct spaces, the determinant of $w$ uses the two chosen volume coordinates.

\begin{ex}[Why one first removes linear dependencies]
Suppose the source list consists of two copies of a nonzero matrix. Its coefficient map $k^2\to\mathcal A$ has a one-dimensional kernel. Fixing the original pair of changes of basis to the identity leaves every invertible map on $k^2$ inducing the identity on the quotient by that kernel. In coordinates adapted to kernel and quotient these are the matrices
\[
                    \begin{pmatrix}a&b\\0&1\end{pmatrix},
                \qquad a\in k^\times,\quad b\in k .
\]
There are $q(q-1)$ such matrices. The auxiliary variable changes the exponent in Theorem~\ref{thm:tensors} if one treats this list as a basis. Passing to a basis removes the entire extra group.
\end{ex}

\subsection{Orbits of a pointed system}

Write $H$ for the homogeneous group of one system, including its determinant conditions. Let $z$ be an additional tuple of dense tensors on the same spaces. It may also encode marked subspaces by the unique extension procedure above. Set $H_z=\{h\in H:hz=z\}$. The index $[H:H_z]$ can be exponentially large.

\begin{cor}\label{cor:orbit}
Every polynomial-bit integer function computable in polynomial time from the input and the ordered prime factorizations of $|H|$, $|H_z|$ and $|Hz|$ is in $\GapP$. In particular the bits of the orbit size have $\SPP$ tests. The condition that $z'$ lies in the orbit of $z$ is in $\EP$, and the statistic restricted to this condition admits a signed representation with empty support on negative inputs.
\end{cor}
\begin{proof}
Use the source construction once for the original system and once for the marked one. For each, in the expression for $\mathcal S$, regard the reported divisor in the selected row as an output label on every signed record. For a fixed value $e$ of this label, the total weight is $[e=h]$ where $h$ is the order being computed. This is the same identity as for $\mathcal S$ with the statistic $d\mapsto[d=e]$. Its proof works simultaneously for all labels.

Take the product of the two signed records with labels $e_1,e_2$. Its signed mass is concentrated at the correct pair. Give zero weight to pairs violating $e_2\mid e_1$. For every other pair form the third integer $e_1/e_2$ and use the prescribed function as the weight. At the true pair the third integer is $|Hz|$ by orbit-stabilizer. The unique factorization checks and Lemma~\ref{lem:account} implement the calculation. For the decision, compare the systems marked by $z$ and $z'$ keeping the original data unchanged. Multiply by the supported indicator for that comparison to obtain the final assertion.
\end{proof}

This use of the ratio is justified by joint labels and concentration of the signed mass. A ratio of arbitrary $\GapP$ functions need not have such an interpretation. The argument extends verbatim to polynomially many pointed systems and their successive stabilizers, using a product of the signed records. The bit length is the sum of their lengths plus the polynomial bound for the output weight.

\subsection{A test for a symmetry moving one of several marks}

Assume $z_1,\ldots,z_r$ are additional marks, and a polynomial-time test on a proposed $g$ decides the condition that it fixes each of these marks. For marks encoded as above the subgroup fixing them all is another tensor stabilizer. The existence of $g\in H$ moving some mark is equivalent to $|H|>|H_{z_1,\ldots,z_r}|$. The joint statistic construction gives an $\SPP$ test immediately. For marks that are points in a polynomially bounded invariant set one can also give a power-of-two count.

\begin{cor}
Let a polynomial-size set of distinct marked tuples on a given system be listed explicitly and invariant under $H$. For any specified subset of that list, the existence of an element of $H$ moving at least one mark in the subset is in $\EP$.
\end{cor}
\begin{proof}
For every mark in the subset and every different mark in the list, test orbit membership by comparing the two pointed systems. Take the disjunction by Theorem~\ref{thm:closure}. The invariant-set hypothesis ensures that any move is seen by one of the listed comparisons. The empty disjunction is false.
\end{proof}

The invariant list is an actual hypothesis in this last argument. For instance the natural space of a linear action has $q^n$ vectors, which cannot in general be used as a polynomial-size list. The order statistic for a point remains available in that situation.

\section*{Disclosure}
The mathematics and text were developed primarily with AI assistance. OpenAI Codex assisted with proof development, literature searches, drafting and review. No formal verification or independent peer review is claimed.

\end{document}